\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Two denominator primes in cyclotomic towers},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Two denominator primes in cyclotomic towers}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 26 December 2026}

\begin{document}
\maketitle
\begin{abstract}
We prescribe the first coordinates of solutions to an
equation in four unknowns over a sparse localisation of
a compositum of real cyclotomic towers.
A height estimate and a sieve let us add a pair of primes
for each prescribed output, and descent excludes new
solutions from complex conjugation.
Three variables suffice for exact counts on smooth rational
surfaces at the finite levels.
On the full real tower two circles recover rationality,
and reciprocal cyclotomic polynomials handle residue fields
of even degree.
Each prescribed first coordinate has infinitely many lifts
and every lift uses both primes of its pair.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}
Poonen~\cite{Poo131} proved undecidability over certain
large subrings of the rationals by controlling the primes
in denominators of points on elliptic curves. Shlapentokh~\cite{ShTower133}
studied definability over large subrings of quadratic
extensions of totally real fields. We ask how many
coordinates and distinct denominator primes suffice when
one support must serve all layers of a tower. Sun and
Xie~\cite[Theorem~1.1]{SX} treat ordinary integer and
nonnegative integer witnesses. In our setting the support
of the allowed denominators is chosen during the construction.
We aim to count the points exactly, keep one witness integral
and use just two primes for the other.

The companion manuscript~\cite{Comp133} gives a polynomial
of witness degree \(5462\) in Theorem M\,490.1, and an
affine cubic allowing up to three denominator primes in
Theorem M\,690.7. References prefixed with M use the
numbering of that manuscript. We use its prime tuple
argument (Lemma M\,485.2), height estimate
(Lemma M\,690.3) and sieve for cubic covers
(Lemma M\,690.4). The degree reduction uses the quantitative
bound for 54 positions of the Polymath project~\cite{Polymath131}.

\begin{definition}
For a set \(U\) of rational primes let
\(\Z[U^{-1}]\) consist of rationals whose denominators
are supported on \(U\). For a number field \(K\) put
\(\mathcal O_K[U^{-1}]=\mathcal O_K\cdot\Z[U^{-1}]\).
The witness degree of \(P(t,Z,V)\) is its total degree
in \(Z,V\) over \(\Z[t]\). We use \(\mathbb N=\{0,1,\ldots\}\).
\end{definition}
\begin{restated}{th:geom131}
There is a fixed polynomial \(P(t,Z,V)\in\Z[t,Z,V]\) of total
degree \(54\) in \(Z,V\), linear in \(V\), with the following
property. Given a computably enumerable relation
\(\mathcal A\subseteq\Z\times\mathbb N\) and a computable
nondecreasing unbounded \(B\colon\mathbb N\to\mathbb N\), one can
construct a recursive set \(S\) of primes congruent to three
modulo four with
\[
 \#(S\cap[1,X])\le B(\lfloor X\rfloor),\qquad
 \sum_{q\in S}q^{-\epsilon}<\infty\quad(\epsilon>0).
\]
It is the disjoint union of two-element sets \(B_{t,j}\), one
for each \((t,j)\in\mathcal A\). For each such pair there are
a positive integer \(Z_{t,j}\) and a positive rational \(V_{t,j}\)
with reduced denominator exactly \(\prod_{q\in B_{t,j}}q\).
For every \(U\subseteq S\) and integer \(t\), all solutions of
\(P(t,Z,V)=0\) over \(\Z[U^{-1}]\) are precisely
\[
       (Z_{t,j},V_{t,j}),\qquad
       (t,j)\in\mathcal A,\quad B_{t,j}\subseteq U .
\]
At every integer \(t\) the curve over \(\Q\) is an affine
line with two distinct rational points removed. In particular
it is smooth and geometrically integral.
\end{restated}

To see why 54 suffices, consider shifts \(2^i f\) of a
common multiple of \(M\), with \(f\) a unit modulo \(M\).
For positions \(i=2,\ j=5\) the difference is \(28f\)
and the ratio is \(32/4=8\) modulo \(M\). Positions
\(i=0,\ j=3\) have difference \(7f\) and give the same
ratio. The construction in Figure~\ref{fig:ratio131}
keeps that ratio while normalising both differences.

\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=large,row sep=large]
(P_i,P_j)\arrow[r,"A/(2^j-2^i)"]\arrow[d,"P_j/P_i"']&
 (Z,Z+Af)\arrow[d,"(Z+Af)/Z"]\\
 2^{j-i}\bmod M\arrow[r,equal]&2^{j-i}\bmod M
\end{tikzcd}
\caption{The index difference specifies one of 53 powers of
two. An additional linear factor makes the numerator agree
at the two deleted points of the affine line.}
\label{fig:ratio131}
\end{figure}

In Corollary~\ref{cor:imag131} the fields are
\(K_0=\Q(i)\) and \(K_j=\Q(\sqrt{-w_j})\) for distinct
primes \(w_j\equiv3\bmod4\). They are jointly linearly
disjoint and every prime of \(S\) is inert in all of them.
\begin{restated}{th:reject131}
There is a fixed polynomial \(P_*(t,Z,V)\in\Z[t,Z,V]\)
of total witness degree \(54\), linear in \(V\), with all
the properties of Theorem~\ref{th:geom131} and
Corollary~\ref{cor:imag131}, and with the following
additional property. For each \(U\subseteq S\), each \(K_j\)
in that corollary, and each ring
\[
              \Z[U^{-1}]\subseteq R
                  \subseteq\mathcal O_{K_j}[U^{-1}],
\]
the entire solution set in \(R^3\), including the input, is
\[
 \{(t,Z_{t,a},V_{t,a}):
         (t,a)\in\mathcal A,\ B_{t,a}\subseteq U\}.
\]
In particular every \(t\in R\setminus\Z\) is rejected.
\end{restated}

Corollary~\ref{cor:tuple131} makes the same support work
for programs of every positive input arity. Inverting no
prime gives no witness pair. The results concern the
indicated localised rings and give no decision statement
about the full fields.
Can the support condition be removed with one more
ordinary integer? Write \(D_S\) for the positive integers
supported on the prime set \(S\), put
\(D_S^\pm=D_S\cup(-D_S)\), and let
\(I_F=\{d\in\Z:\exists y\in\Z,\ F(d,y)=0\}\) for
\(F\in\Z[D,Y]\). We answer the question for exact
tests of the support itself.
\begin{restated}{th:smooth132}
The following classifications hold without a computability
assumption on \(S\).
\begin{enumerate}
\item \(I_F=D_S\) for some \(F\) if and only if \(S\) is empty.
\item \(I_F=D_S^\pm\) for some \(F\) if and only if \(S\) is
empty or its complement in the primes is finite and nonempty.
\end{enumerate}
\end{restated}

The proof uses Siegel's theorem in the formulation
recalled by Alvanos, Bilu and Poulakis~\cite{ABP}.
A construction that preserves only the existence of a
solution need not preserve either coordinate projection.

The support can also be chosen simultaneously over
\(L_m=\Q(\zeta_{3^{m+1}})\), \(m\ge0\). Write \(K_m=L_m^+\)
and use subscript \(\infty\) for the unions. For a ring
\(D\) put \(D_U=D[U^{-1}]\). Theorem~\ref{th:tower133}
uses a polynomial \(P_\circ\) with the properties of
Theorem~\ref{th:geom131} and the same notation
\(S,\mathcal A,B_{t,j},Z_{t,j}\) for its data. At the
infinite level it imposes an order condition at two.
The following result treats the full real tower.
\begin{restated}{th:real133}
There is a fixed polynomial \(\Psi(t,Z,A_1,X,R)\) over \(\Z\)
with the following properties. Take \(S\), the relation
\(\mathcal A\) and the designated triples of
Theorem~\ref{th:tower133}. Let \(k\) be a totally real
Galois extension of \(\Q\) that is a directed union of finite
Galois extensions of odd degree in each of which every
\(q\in S\) is inert. This includes every \(K_m\) and
\(K_\infty\). Let \(C\) be any unital subring of
\((\mathcal O_k)_S\) and let \(U=\{q\in S:1/q\in C\}\).
Then
\[
 \begin{split}
   &\{(t,Z)\in C^2:(\exists A_1,X,R\in C)\
                  \Psi(t,Z,A_1,X,R)=0\}\\
   &\qquad=\{(t,Z_{t,j}):(t,j)\in\mathcal A,\
                                   B_{t,j}\subseteq U\}.
 \end{split}
\]
Every solution has all its coordinates in \(\Q\). Each
displayed pair has infinitely many lifts using only the two
primes in \(B_{t,j}\), and both primes are necessary in every
lift. Here a prime is used if it divides a reduced denominator
of at least one coordinate.

For every integer \(t\) the hypersurface in four unknowns is
a geometrically integral rational threefold. All solutions
over the indicated rings are smooth points over \(\Q\).
For any finite set of rational primes there is a Zariski
dense set of smooth rational points integral at all those
primes simultaneously.
\end{restated}

For example \(K_1=\Q(\zeta_9)^+\) has degree three.
Every selected prime \(q\equiv2\bmod9\) has order six
modulo nine, hence order three modulo the subgroup
\(\{1,-1\}\). Thus \(q\) is inert in \(K_1\).
If a subring inverts just one prime of a designated pair
and no others, the projection is empty. Inverting both
gives exactly one pair \((t,Z)\), since the blocks are
disjoint. It has infinitely many lifts. Theorem~\ref{th:surface133}
gives exact counts of entire triples with a different
choice of ring.

A separate construction permits any finite set \(E_0\)
of primes containing two and three. Write \(K(E_0)\)
for the compositum of the real cyclotomic \(\Z_\ell\)-extensions
for \(\ell\in E_0\), and \(H_n\) for its layer of degree
\(n\), for \(n\) supported on \(E_0\). The lifts over a
subring \(C\) count prescribed pairs as in the preceding
statement.
\begin{restated}{th:even133}
Given \(E_0\), there are fixed integer polynomials
\(P_E(t,Z,V)\) and \(\Psi_E(t,Z,A_1,X,R)\), with
\(P_E\) linear in \(V\) and of degree \(54\) in \(Z,V\).
For each relation and sparsity bound in
Theorem~\ref{th:geom131} one can choose a single recursive
support \(S\) and designated triples with the two sparsity
bounds and the disjoint pairs \(B_{t,j}\) of that theorem.
Each \(q\in S\) is inert in every \(H_n\).
\begin{enumerate}
\item At every finite layer \(H_n\), and over a specified
CM quadratic extension \(H_n'\) of that layer, the complete
description in Theorem~\ref{th:tower133}(i) holds for
\(P_E\), with a computable finite exceptional list.
For the universal relation one thus obtains two-variable
undecidability and the exact three-variable counts on
smooth rational surfaces of Theorem~\ref{th:surface133},
including its local conclusions. The exponent of two
used to remove exceptions may depend on \(n\).
\item Over every unital subring of
\((\mathcal O_{K(E_0)})_S\), \(\Psi_E\) has exactly
the projection in Theorem~\ref{th:real133}, with
\(U=\{q\in S:1/q\in C\}\) for the chosen subring \(C\).
All its solutions are rational. Each projected pair has
infinitely many lifts supported on its own two primes,
and both are necessary. The geometric and approximation
conclusions of that theorem hold. In particular the
universal construction gives undecidability with four
unknowns simultaneously on all
\[
                  \Z_S\subseteq C\subseteq
                             (\mathcal O_{K(E_0)})_S.
\]
\end{enumerate}
The polynomial input substitutions can be taken to reject
all tuples with a noninteger entry over the indicated
real rings.
\end{restated}

For \(E_0=\{2,3\}\), take the support primes two modulo
eleven. Two has order ten, so \(q^{2^a3^b}\) is never one
modulo eleven. This is the calculation that permits the
same two forms at all the finite levels of the compositum.
Corollary~\ref{cor:allreal133} describes a different
choice in which one support serves all positive degrees
but the four-variable polynomial can vary.

\section{Two denominator primes and a polynomial of witness degree 54}
\label{sec:geom131}

Theorem~\textup{M\,490.1} allows extension rings and tuples of
inputs. Its polynomial has degree \(5462\) in the two witnesses.
Here we work over localisations of \(\Z\) with one ordinary integer
input. In this setting we can use 54 prime positions and retain
only the difference of their indices. To do this we take the shifts
in geometric progression and impose a congruence modulo an auxiliary
polynomial coprime to the shift size. The congruence also provides
the height bound.

\begin{theorem}\label{th:geom131}
There is a fixed polynomial \(P(t,Z,V)\in\Z[t,Z,V]\) of total
degree \(54\) in \(Z,V\), linear in \(V\), with the following
property. Given a computably enumerable relation
\(\mathcal A\subseteq\Z\times\mathbb N\) and a computable
nondecreasing unbounded \(B\colon\mathbb N\to\mathbb N\), one can
construct a recursive set \(S\) of primes congruent to three
modulo four with
\[
 \#(S\cap[1,X])\le B(\lfloor X\rfloor),\qquad
 \sum_{q\in S}q^{-\epsilon}<\infty\quad(\epsilon>0).
\]
It is the disjoint union of two-element sets \(B_{t,j}\), one
for each \((t,j)\in\mathcal A\). For each such pair there are
a positive integer \(Z_{t,j}\) and a positive rational \(V_{t,j}\)
with reduced denominator exactly \(\prod_{q\in B_{t,j}}q\).
For every \(U\subseteq S\) and integer \(t\), all solutions of
\(P(t,Z,V)=0\) over \(\Z[U^{-1}]\) are precisely
\[
       (Z_{t,j},V_{t,j}),\qquad
       (t,j)\in\mathcal A,\quad B_{t,j}\subseteq U .
\]
At every integer \(t\) the curve over \(\Q\) is an affine
line with two distinct rational points removed. In particular
it is smooth and geometrically integral.
\end{theorem}

This version allows the numerator of \(V\) to vary.
The construction does not give a cubic with these same
two-prime and integrality properties.

\subsection{The two congruences}

Use \(k=54\) and define
\[
 \begin{aligned}
  d_{ij}&=2^j-2^i\quad(0\le i<j<k),&
  A&=\operatorname{lcm}_{i<j}d_{ij},&
  D&=\sum_{u=1}^{53}u=1431,\\
  J(Y)&=(1-2^D Y)\prod_{u=1}^{53}(2^u-Y).
 \end{aligned}
\]
In particular \(J(1)\ne0\). Take a prime
\(\lambda>53\) not dividing \(AJ(1)\). Put
\[
     Q_0=4\prod_{\substack{3\le q\le53\\q\ {\rm prime}}}q,
       \qquad \Delta=Q_0\lambda .
\]
Take a prime \(p>2^{6000}(27A\Delta)^{1200}\) and put
\(\beta=20pA\Delta\). All choices can be made by taking the
least allowed prime. In this section a permitted prime is a
prime greater than \(p\) congruent to three modulo four. Set
\begin{equation}\label{eq:mods131}
 \begin{aligned}
   G&=1+(\beta t)^2,& F&=1+(1+\beta t)^2,&
   f&=\Delta F^3,\\
   g&=Af,& M&=pG^{2000},&
   H(Z)&=(Z-2^D(Z+g))\prod_{u=1}^{53}
                         \big((2^u-1)Z-g\big).
 \end{aligned}
\end{equation}
Thus \(H(Z)=Z^{54}J((Z+g)/Z)\). The final exponent \(-D\)
in the list of roots of \(J\) was chosen so that
\[
                   H(0)=H(-g)=2^D g^{54}=:H_0 .
\]
For all integer \(t\), none of \(A,f,M\) has a permitted prime
divisor. This uses the fact that \(-1\) is a nonsquare at
a prime congruent to three modulo four. Also \(f\) is injective
on \(\Z\), since \(\beta\) does not divide two.

The polynomials \(H_0\) and \(M\) are comaximal in \(\Z[t]\).
Indeed each prime divisor of \(2A\Delta\) is invertible
modulo \(G\), as \(G\) reduces to one at these primes.
Writing \(v=\beta t\), we have
\[
       (F-G)(1-2v)=5-4G .
\]
As five is invertible modulo \(G\), so is \(F\). These inverses
lift modulo \(G^{2000}\) by a finite geometric sum. Modulo
\(p\) we have \(G=1,F=2\), so the assertion follows by the
Chinese remainder theorem. Fix \(E\in\Z[t]\) satisfying
\(E H_0\equiv1\bmod M\).
Define
\[
 \begin{aligned}
  W(Z)&=A^2 E\,\frac{H(Z)-H_0}{Z(Z+g)}
               =\sum_{i=0}^{52}w_i(t)Z^i,\\
  K(t)&=1+\sum_{i=0}^{52}w_i(t)^2,\\
  U_0(Z)&=A^2+Z(Z+g)\big(W(Z)+MK(t)(1+Z^{52})\big),\\
  P(t,Z,V)&=M Z(Z+g)V-U_0(Z).
 \end{aligned}
\]
The division defining \(W\) is exact in \(\Z[t,Z]\) by the
two evaluations of \(H\). For positive integral \(Z\) and
integer \(t\),
\[
            |W(Z)|\le (K(t)-1)(1+Z^{52}).
\]
In particular \(U_0(Z)>0\), and the degree in the witnesses
is exactly 54 since \(w_{52}(t)+MK(t)>0\).
The values \(U_0(0)=U_0(-g)=A^2\) give the asserted description
of each fibre.

For a finite set \(T\) of permitted primes write
\(R_T=\Z[T^{-1}]\). For \(t\in\Z,\ Z\in R_T\) there is
a \(V\in R_T\) with \(P(t,Z,V)=0\) if and only if
\begin{equation}\label{eq:divide131}
                   Z(Z+g)\mid A^2,\qquad M\mid H(Z)
                     \quad\hbox{in }R_T .
\end{equation}
Such \(V\) is unique. Indeed \(U_0\) reduces to \(A^2\)
modulo \(Z(Z+g)\) and to \(A^2 E H(Z)\) modulo \(M\).
The factor \(A^2 E\) is invertible modulo \(M\), and the
first divisibility makes \(Z(Z+g)\) coprime to \(M\).
This proves both implications.

\subsection{Heights for all integer inputs at once}

\begin{lemma}\label{lem:geomheight131}
For any finite permitted support \(T\), the complete list of
solutions with \(t\in\Z\), \(Z,V\in R_T\) is finite and
computable from \(T\). The list is empty at \(T=\varnothing\).
If \(\#T\) remains bounded and its primes are at most
\(N^{O(1)}\), then the logarithmic heights of \(t,Z\) and
\(z=(Z+g)/Z\) are \(N^{o(1)}\) uniformly.
\end{lemma}

\begin{proof}
At each prime \(q\notin T\) the two valuations of \(Z,Z+g\)
are equal and lie in \([0,v_q(A)]\). Indeed their sum is
at most \(2v_q(A)\), and their difference as elements is
divisible by \(A\), so unequal valuations would force their
minimum to be at least \(v_q(A)\), a contradiction.
Consequently \(z\) is a \(T\)-unit and \(z\equiv1\bmod\lambda\).
Thus \(J(z)\ne0\) since \(\lambda\nmid J(1)\).
The two divisibilities in \eqref{eq:divide131} imply
\(M\mid J(z)\) in \(R_T\), because \(Z\) is invertible
modulo \(M\). In particular, writing \(h\) for logarithmic
height and \(H_z=h(z)\), we have
\[
 \log p+2000\log G
     \le h(J(z))\le 54 H_z+2916\log 2 .
\]
For the lower bound the reduced numerator of \(J(z)\) is
a nonzero multiple of \(M\). The upper bound follows by
applying the linear factors to the reduced numerator and
denominator of \(z\). As \(F\le3G\), the choice of \(p\)
gives, since \(2000>10\cdot54\cdot3\),
\begin{equation}\label{eq:height131}
                       H_z>10(1+\log g).
\end{equation}
In particular the empty support, with only the units
\(\pm1\), has no solution.

At the primes outside \(T\) the orders of \(1-z\) equal
\(v_q(g)-v_q(Z)\) and are nonnegative. Hence
\[
 h(1-z)=L+\sum_{v\in T\cup\{\infty\}}\log^+|1-z|_v^{-1},
 \qquad \log f\le L\le\log g .
\]
Here the lower bound uses \(g=Af\) and the absence of
permitted prime divisors of \(f\). For fixed nonempty \(T\)
the sum is effectively \(O_T(\log(2+H_z))\)
by Bugeaud and Kaneko~\cite[Theorem~2.1]{BK131}.
Use the rational bases in \(T\) and \(-1\), with exponents
bounded in absolute value by \(1+H_z/\log 2\). The product
\(z\ne1\) meets their nonvanishing hypothesis. The real
and the finitely many nonarchimedean estimates apply to
this same product. Since
\(h(1-z)\ge H_z-\log2\), this and \eqref{eq:height131}
give an effective bound on \(H_z\) and then on \(t\).
Enumerate \(t,z\) in the bounded ranges, recover
\(Z=g/(z-1)\) and \(V\), and test membership and the
equation exactly.

For the uniform claim suppose \(H_z\ge N^\epsilon\) on a
sequence with fixed \(\epsilon>0\). As in the proof of
Lemma~\textup{M\,690.3}, the archimedean contribution
is \(o(H_z)\) by the logarithmic forms bound with a bounded
number of generators of height \(O(\log N)\). By
\eqref{eq:height131} the finite sum on \(T\) is now between
\(H_z/2\) and \(2H_z\). The determinant estimate stated and
applied in that lemma rules this out. The formula for \(f\)
and \(Z=g/(z-1)\) give the other two estimates.
\end{proof}

\subsection{Geometrically spaced shifts}

\begin{lemma}\label{lem:geomstep131}
Given a finite permitted support \(T\), an integer \(t\)
and a cutoff, one can effectively find two permitted primes
above the cutoff and all primes of \(T\) whose adjunction
adds precisely one entry to the list in
Lemma~\ref{lem:geomheight131}. Its input is \(t\), its
first witness is a positive integer and its second witness
is positive with reduced denominator the product of the
two new primes.
\end{lemma}

\begin{proof}
Freeze \(t\) and its values in \eqref{eq:mods131}. Choose
a positive \(c\) with \(c\equiv3\bmod4\),
\(c\equiv1\bmod q\) for odd \(q\mid Q_0\), and
\(c\equiv0\bmod M\). Such a choice exists since \(M\)
is prime to \(Q_0\). For \(0\le i<54\) take
\[
            L_i(n)=Q_0 M n+c+2^i f .
\]
Every value is three modulo four. At primes dividing
\(Q_0\) or \(M\) all classes are allowed, using
\((2f,M)=1\). All remaining primes are greater than
54, so fewer than the full set of classes are excluded.
This is an admissible system with distinct constants.

There are \(N^{1-o(1)}\) integers \(n\in[N,2N]\) for which
at least two of these forms are prime. Indeed in the proof
of Lemma~\textup{M\,485.2} for fixed common leading coefficient,
use \(M_{54}>4.00238\) from
\cite[Theorem~3.9(vii)]{Polymath131} in place of \(M_{105}>4\).
That argument only needs the ratio strictly above four.
The fixed coefficient, small-prime product and
Bombieri--Vinogradov estimates are unchanged, and the
weights are \(N^{o(1)}\) individually.

For each such \(n\) pick one pair \(i<j\) with
\(P_i=L_i(n),P_j=L_j(n)\) prime. For large \(N\) both
are permitted and new. Put \(d=d_{ij}\) and
\[
   T'=T\cup\{P_i,P_j\},\qquad
   Z_0=(A/d)P_i,\qquad Z_0+g=(A/d)P_j,\qquad z_0=P_j/P_i.
\]
The first divisibility in \eqref{eq:divide131} holds over
\(R_{T'}\). The congruence \(z_0\equiv 2^{j-i}\bmod M\)
gives the second. Thus there is a unique \(V_0\).
It is positive, and
\[
            V_0=\frac{1}{M}
               \left(\frac{d^2}{P_iP_j}
                     +W(Z_0)+MK(t)(1+Z_0^{52})\right).
\]
Its orders at \(P_i,P_j\) are both \(-1\). At any old
prime in \(T\) the displayed expression is integral
since \(M\) has no permitted prime divisor. Hence its
reduced denominator is exactly \(P_i P_j\).

We bound the choices of \(n\) admitting an additional new
entry. Fix the selected pair of indices. Write \(t',Z',V'\)
for an entry over \(R_{T'}\) and put \(z'=(Z'+g(t'))/Z'\).
By Lemma~\ref{lem:geomheight131}, \(Z'/A,z'\) arise from
\(N^{o(1)}\) pairs of monomials \(\mathcal X,\mathcal Z\)
in \(P_i,P_j\) with integral exponents of absolute value
\(N^{o(1)}\) and nonzero rational coefficients of logarithmic
height \(N^{o(1)}\). Indeed the coefficients involve only
old primes and primes of \(A\), with all exponents bounded
by the corresponding heights divided by \(\log2\).
The necessary cube condition is
\[
                   (Z'/A)(z'-1)/\Delta=F(t')^3 .
\]
Apply Lemma~\textup{M\,690.4} with one variable
\(U=P_j\), the fixed difference \(d f\), and \(P=U-d f=P_i\).
The upper scale \(2Q_0MN+c+2^jf\) is comparable to \(N\)
and \(P_j\) exceeds half that scale. The proof of that
lemma works for any fixed nonzero scalar \(\Delta\).
Since \(P_j\) determines \(n\), the total number of
exceptions with \(\mathcal Z\) nonconstant and not a
permutation of \(0,1,\infty\) applied to \(z_0\) is
\(O(N^{1-7/250+o(1)})\).

For constant \(\mathcal Z\), the possible \(z'\ne1\) are
old units. The numerators of \(z'-1\) over all these
possibilities have \(N^{o(1)}\) distinct prime divisors in
total. Exclude any \(n\) for which one of these equals
\(P_i\) or \(P_j\), at a cost of \(N^{o(1)}\).
Now \(Z'=g(t')/(z'-1)\) is a unit at both new primes,
as is \(Z'+g(t')=Z'z'\). The formula defining \(P\)
then makes \(V'\) integral there since \(M(t')\) is
also a unit. This entry already belonged to the old list.

For a permutation, both \(z'\) and \(z_0\) reduce to one
at \(\lambda\), so only \(z_0\) and \(1/z_0\) can occur.
The latter is impossible. In fact \(J(z')\equiv0\bmod p\)
for every entry, and the roots modulo \(p\) are
\(2^u\) for \(1\le u\le53\) and \(2^{-D}\).
The inverse \(2^{-(j-i)}\) of \(z_0\bmod p\) is none of
these since \(p>2^{2D}\). Thus \(z'=z_0\), and
\[
                \frac{f(t')}{f(t)}=\frac{Z'}{Z_0}.
\]
Away from \(A\) and \(T'\) the right side has order zero
by the first divisibility in \eqref{eq:divide131}.
At all primes in \(T'\) the left side has order zero.
At odd primes dividing \(A\), \(F\equiv2\) identically,
and at two we have \(F\equiv2\bmod4\), since \(4\mid\beta\).
Hence the left side has order zero at primes dividing
\(A\) as well. Positivity forces \(f(t')=f(t)\), so
\(t'=t\) by injectivity, and both witnesses agree with
the designated ones.

There are only finitely many choices of the pair of indices.
The total exceptional count is therefore smaller than
\(N^{1-o(1)}\) by a fixed power of \(N\).
This proves existence above any cutoff. To find a pair,
enumerate candidates and compare the two complete finite
lists using Lemma~\ref{lem:geomheight131}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:geom131}]
Follow the schedule in the proof of
Theorem~\textup{M\,690.1}, applying Lemma~\ref{lem:geomstep131}
to each waiting pair. More explicitly, serve at most one
request per round, in order of arrival without repetitions.
After \(m\) primes have been added, the next two must exceed
all earlier primes, the round number, \(2^{(m+2)^2}\) and
a point where \(B\) reaches \(m+2\). Each round terminates,
including an empty round, and simulating the first \(q\)
rounds decides membership of \(q\). The growth requirements
give both sparsity statements. The initial list is empty,
each new pair adds exactly the prescribed entry, and every
solution over the union occurs at some finite stage.
For any \(U\subseteq S\) the two primes in the reduced
denominator of \(V\) are necessary and sufficient for
retaining the entry because \(Z\) is integral.
\end{proof}

In particular the affine coding \(I_i(e)=2^i(2e+1)\)
and the disjoint assignment of blocks in
Theorem~\textup{M\,690.8} work unchanged with \(P\).
Every affirmative entry now has exactly two denominator
primes. The equation still requires the chosen localisation.
Taking \(U=\varnothing\) gives no integral pair at any
integer input.

\subsection{An infinite sequence of imaginary quadratic fields}

\begin{corollary}\label{cor:imag131}
With the same polynomial \(P\) as in Theorem~\ref{th:geom131}
one can choose \(S\) and a computable sequence
\[
              K_0=\Q(i),\qquad K_j=\Q(\sqrt{-w_j})\quad(j\ge1)
\]
of jointly linearly disjoint imaginary quadratic fields, with
\(w_j\) distinct primes congruent to three modulo four, so that
every \(q\in S\) is inert in every \(K_j\).
For every \(U\subseteq S\), every \(j\ge0\) and every
\(t\in\Z\), the full solution set of \(P(t,Z,V)=0\) over
\(\mathcal O_{K_j}[U^{-1}]\) is exactly its solution set
over \(\Z[U^{-1}]\). The same is true over any intermediate
ring between these two. This assertion applies to the fields
individually and makes no claim for their composita.
\end{corollary}

\begin{proof}
First we arrange inertness. At the start of round \(j\ge1\)
in the schedule of Theorem~\ref{th:geom131}, even if there
is no request, choose a prime \(w_j\) exceeding \(p\),
\(2^{128}\), all earlier \(w_i\), and all primes already
in the support. Require
\[
       w_j\equiv3\bmod4,\qquad
       w_j\equiv1\bmod q\quad\text{for every old prime }q.
\]
This search terminates by the Chinese remainder theorem and
Dirichlet's theorem. The old primes satisfy
\(({-w_j}/q)=-1\) since \(q\equiv3\bmod4\).
The square classes of \(-1,-w_1,-w_2,\ldots\) are independent
over \(\mathbf F_2\), as is seen by taking the orders at the
distinct \(w_i\) and then using the sign. This proves the
linear disjointness assertion.

When serving a request in round \(j\), we require both
new primes to exceed all \(w_i\) chosen so far. For each
\(w=w_i\), \(1\le i\le j\), write \(\chi\) for the quadratic
character modulo \(w\), with \(\chi(0)=0\). Since \(w>p\)
and \(w\equiv3\bmod4\), it is prime to \(Q_0 M\).
We can prescribe a residue of \(n\bmod w\) in the proof of
Lemma~\ref{lem:geomstep131} so that
\[
                    \chi(L_a(n))=-1\qquad(0\le a<54).
\]
Indeed \(b=Q_0 M n+c\) runs over the full residue field.
Take \(s_1,\ldots,s_h\) to be the distinct residues among
\(2^a f\bmod w\) with \(0\le a<54\). The count of \(b\)
with all \(b+s_\nu\) nonsquares is at least
\[
 \begin{split}
   2^{-h}\sum_{b\in\mathbf F_w}
           \prod_{\nu=1}^h(1-\chi(b+s_\nu))-h
       &\ge 2^{-h}w-(h-1)\sqrt w-h>0.
 \end{split}
\]
For the first inequality in this count we remove the at most
\(h\) residues giving a zero. For the second, a term of the
expansion involving \(r\ge1\) distinct factors has character
sum of absolute value at most \((r-1)\sqrt w\). To see this,
apply Hasse--Weil to the smooth projective model of
\(y^2=\prod_{\nu\in I}(b+s_\nu)\), \(\#I=r\).
The genus is \(\lfloor(r-1)/2\rfloor\) by Riemann--Hurwitz.
There is one point at infinity for \(r\) odd and there are
two for \(r\) even since the polynomial is monic. The
resulting error bound is \(2\lfloor(r-1)/2\rfloor\sqrt w\)
plus at most one for even \(r\), as required.
The last strict inequality uses \(h\le54\) and \(w>2^{128}\).

Combine these prescriptions by the Chinese remainder theorem.
Substituting \(n=n_0+(\prod_{i=1}^j w_i)m\) gives another
fixed system of 54 linear forms with the same positive
leading coefficient as one another and distinct constants.
At primes dividing the new multiplier all values are nonzero,
and at other primes admissibility is unchanged. The prime
count in Lemma~\ref{lem:geomstep131} thus still applies in
the variable \(m\). For that round the multiplier is fixed,
so the upper scale for the two primes remains comparable to
the length scale for \(m\), and each prime value determines
\(m\). The argument excluding additional entries therefore
holds with the same power saving. List comparison still gives
a terminating search. For either selected prime \(q\), quadratic
reciprocity gives
\[
                   \left(\frac{-w_i}{q}\right)
                 = \left(\frac{q}{w_i}\right)=-1
                        \quad(1\le i\le j).
\]
Inertness in \(K_0\) follows from \(q\equiv3\bmod4\).
This proves all the required inertness and computability
properties, without changing the sparsity bounds.

It remains to check the complete solution set in each field.
Fix \(K=K_j\) and a point over \(\mathcal O_K[U^{-1}]\).
Put \(z=(Z+g)/Z\). At every prime ideal outside \(U\)
the same valuation argument as in
Lemma~\ref{lem:geomheight131}, applied to \(Z(Z+g)\mid A^2\),
gives order zero for \(z\). Each prime above \(U\) is fixed
by complex conjugation, by inertness. Thus
\(\zeta=z/\overline z\) is an ordinary unit of \(K\).
At every prime ideal above \(\lambda\) one has
\(z\equiv\overline z\equiv1\), since \(\lambda\mid g\),
\(\lambda\nmid A\) and \(\lambda\notin U\).
An ordinary unit of an imaginary quadratic field has
complex absolute value one. If \(\zeta\ne1\), the positive
integer \(N_{K/\Q}(1-\zeta)=|1-\zeta|^2\) would be at most
four and divisible by \(\lambda>53\), which is impossible.
Consequently \(z\) is rational, and so are \(Z=g/(z-1)\)
and \(V=U_0(Z)/(MZ(Z+g))\). Intersecting the localised
ring with \(\Q\) gives \(\Z[U^{-1}]\), as claimed.
\end{proof}

\subsection{Excluding noninteger inputs}
\label{sec:reject131}

The quantification over inputs in Theorem~\ref{th:geom131}
can itself be taken over the ring. The following variant uses
the same witness degree and a larger fixed coefficient.

\begin{theorem}\label{th:reject131}
There is a fixed polynomial \(P_*(t,Z,V)\in\Z[t,Z,V]\)
of total witness degree \(54\), linear in \(V\), with all
the properties of Theorem~\ref{th:geom131} and
Corollary~\ref{cor:imag131}, and with the following
additional property. For each \(U\subseteq S\), each \(K_j\)
in that corollary, and each ring
\[
              \Z[U^{-1}]\subseteq R
                  \subseteq\mathcal O_{K_j}[U^{-1}],
\]
the entire solution set in \(R^3\), including the input, is
\[
 \{(t,Z_{t,a},V_{t,a}):
         (t,a)\in\mathcal A,\ B_{t,a}\subseteq U\}.
\]
In particular every \(t\in R\setminus\Z\) is rejected.
\end{theorem}

Keep the notation of \eqref{eq:mods131} but replace
\(\beta\) throughout the construction of \(P\) by
\[
    \beta_*=\beta
       \prod_{\substack{q\le54^3\\q\ {\rm prime}}}q
       \prod_{u=1}^{53}(2^{D+u}-1).
\]
Call the resulting polynomial \(P_*\) and write \(\beta\)
for this enlarged coefficient in this subsection. All
additional prime factors are less than \(p\).
The inverse \(E\), the divisibilities \eqref{eq:divide131},
and the preceding properties at integer inputs remain
valid with the same proofs. We now need three additional
facts. First the finite list must allow localised rational
inputs. Second the two positive quadratic forms obtained
by clearing denominators must distinguish these inputs.
Third the new prime pair must force the required
divisibility between their values.

\begin{lemma}\label{lem:rejectheight131}
Lemma~\ref{lem:geomheight131} holds for \(P_*\) with
\(t\) ranging over all of \(R_T\).
\end{lemma}

\begin{proof}
Write \(t=n/d\) in lowest terms with \(d>0\), put
\(s=d+\beta n\), and define
\[
       F_t=s^2+d^2,\qquad G_t=(s-d)^2+d^2.
\]
Thus \(F(t)=F_t/d^2\), \(G(t)=G_t/d^2\).
We have \((s,d)=1\) because \((\beta,d)=1\).
Neither \(F_t\) nor \(G_t\) has any permitted prime divisor.
Indeed at a prime of \(d\) both are nonzero modulo that
prime, and elsewhere we use the nonsquareness of \(-1\).
Moreover \(G_t\equiv d^2\bmod\beta\) and
\(F_t\equiv2d^2\bmod\beta\). In particular \(G_t\) and
\(\beta\) are coprime. The polynomial identity proving
comaximality of \(F,G\) in \eqref{eq:mods131} shows that
\(F_t,G_t\) are coprime too.

At primes outside \(T\), both \(Z,Z+g(t)\) have the same
order in \([0,v_q(A)]\) by \eqref{eq:divide131}.
Hence \(z=(Z+g(t))/Z\) is a \(T\)-unit and \(z\equiv1\)
at \(\lambda\), so \(J(z)\ne0\). The nonzero numerator of
\(J(z)\) is divisible by \(pG_t^{2000}\), since all primes
of this integer are outside \(T\) and \(Z\) is a unit there.
With \(H_z=h(z)\) and \(g_t=A\Delta F_t^3\) this gives
\[
 \log p+2000\log G_t\le54H_z+2916\log2,\qquad
                H_z>10(1+\log g_t),
\]
using \(F_t\le3G_t\). The sum of positive valuation masses
of \(1-z\) outside \(T\) is at most \(\log g_t\).
Thus the fixed-support logarithmic forms bound and
the uniform determinant estimate in the proof of
Lemma~\ref{lem:geomheight131} apply verbatim.
Since \(G_t=\beta^2 n^2+d^2\), the first inequality also
bounds both the numerator and denominator of \(t\).
Finally \(g(t)=g_t/d^6\) has bounded logarithmic height
in terms of \(H_z\), and \(Z=g(t)/(z-1)\). This proves
all assertions, including the effective enumeration in
lowest terms and the empty initial list.
\end{proof}

\begin{lemma}\label{lem:twonorm131}
For rational \(t,t'\) whose denominators have only
permitted prime divisors, the conditions
\[
                 F_{t'}=F_t,\qquad G_{t'}\mid G_t
\]
imply \(t'=t\).
\end{lemma}

\begin{proof}
The matrices of \(F_t,G_t\) on the column \((s,d)^t\)
are the identity and
\(\left(\begin{smallmatrix}1&-1\\-1&2\end{smallmatrix}\right)\).
The second has eigenvalues \((3\pm\sqrt5)/2\).
Consequently \(1\le G_t/G_{t'}<7\).
From \(F_t=F_{t'}\) and the congruences of the preceding
lemma, \(G_t\equiv G_{t'}\bmod\beta/2\).
Both are units modulo \(\beta/2\), so the integer quotient
is one. In an orthonormal eigenbasis, equality of the two
forms determines both squared coordinates, since the two
eigenvalues are distinct. Up to an overall sign, the only
other possibility is reflection in one of the eigendirections.
Its matrix, up to sign, is
\[
              \frac{1}{\sqrt5}
                    \begin{pmatrix}-1&-2\\-2&1\end{pmatrix}.
\]
It sends no nonzero rational vector to a rational vector.
As \(d,d'>0\), it follows that \(s'=s,d'=d\), and hence
\(t'=t\).
\end{proof}

\begin{lemma}\label{lem:rejectstep131}
For an integer request \(t\), Lemma~\ref{lem:geomstep131}
holds with comparison of the enlarged lists in
Lemma~\ref{lem:rejectheight131}. The extra progressions
in Corollary~\ref{cor:imag131} may be imposed simultaneously.
\end{lemma}

\begin{proof}
The input \(t\) being served is an ordinary integer,
so \(F_t=F(t)\) and \(G_t=G(t)\).
Compute all pairs \((s',d')\) of coprime integers with
\[
 d'>0,\quad d'\text{ supported on permitted primes},
 \quad s'\equiv d'\bmod\beta,\quad
                         (s')^2+(d')^2=F_t .
\]
This list is finite, independent of the new primes and
includes every possible rational \(t'\) with \(F_{t'}=F_t\)
in any permitted localisation. For each pair write
\(t'=(s'-d')/(\beta d')\), which is in lowest terms
by the coprimality conditions. Let \(\mathcal D\) be the
finite set of all prime divisors of the corresponding
\(G_{t'}\), including those of \(G_t\). Every
\(q\in\mathcal D\) is one modulo four, is prime to
\(2\beta F_t\), and exceeds \(54^3\). The congruence
modulo four follows from the primitive sum of two squares.
The coprimality uses \(F_{t'}=F_t\) and
Lemma~\ref{lem:rejectheight131}. The roots of \(J\) are
distinct modulo \(q\). For differences between two
positive exponents this follows from \(q\nmid A\), and
for the last root it follows from the additional factors
in the enlarged coefficient.

Use the forms \(L_i\) of Lemma~\ref{lem:geomstep131},
writing
\[
              b=Q_0M n+c,\qquad L_i=b+2^i f
                           \quad(0\le i<54)
\]
for their running variable \(n\). We can require, for
every \(i<j\), that
\begin{equation}\label{eq:rejectv131}
       v_q\big(J(L_j/L_i)\big)=2000\,v_q(G_t)
                            \qquad(q\in\mathcal D).
\end{equation}
If \(q\mid G_t\), both \(c,Q_0M\) are divisible by
\(q^e\) for \(e=2000v_q(G_t)\), with \(v_q(Q_0M)=e\).
Choose \(n\bmod q\) so that \(v_q(b)=e\).
Then all \(L_i\) are units there, and
\[
          L_j/L_i-2^{j-i}=(1-2^{j-i})b/L_i
\]
has exact order \(e\) since \(q\nmid A\). Distinctness
of the roots proves \eqref{eq:rejectv131} in this case.
If \(q\nmid G_t\), then \(b\bmod q\) is unrestricted.
Exclude \(L_i=0\) for all indices and
\(L_j=\rho L_i\) for all pairs and all roots \(\rho\)
of \(J\bmod q\). Each comparison removes at most one
class since \(f d_{ij}\) is a unit at \(q\).
The number removed is at most
\(54+54\binom{54}{2}<54^3\), leaving a permitted class.
This proves \eqref{eq:rejectv131}.

These progressions are mutually compatible and use
different primes from all \(w_i\) of
Corollary~\ref{cor:imag131}. All forms are units at each
new prescribed prime. The Chinese remainder theorem and
the same substitution as in that corollary preserve
admissibility and the common slope, and the modulus
is fixed during this request. Thus the prime count and
the power saving for the nonconstant, nonpermutation case
in Lemma~\ref{lem:geomstep131} remain valid. In detail,
\(Z'/A,z'\) are still monomials of the stated type since
the outside valuations are unchanged, the uniform height
bound is Lemma~\ref{lem:rejectheight131}, and the cube
test uses \(F(t')^3\) with \(F(t')\) now rational.

For the constant case it is essential to control
denominators of \(t'\). As in Lemma~\ref{lem:geomstep131},
exclude candidates where a fresh prime divides the
numerator of \(z'-1\) for any of the possible old units
\(z'\ne1\). With \(N\) the length scale in the substituted
progression, this excludes only \(N^{o(1)}\) candidates
by the uniform bound on heights. For a remaining candidate,
both new places contribute zero to the positive valuation
mass of \(1-z'\), since \(z'\) is an old unit. Put
\(H'=h(z')\). The mass outside the enlarged support is at
most \(\log g_{t'}<H'/10\). Applying the fixed-support
logarithmic forms bound to the old group alone therefore gives
\[
     H'-\log 2\ \le\ h(1-z')
           \le H'/10+C_T\log(2+H').
\]
For empty \(T\) one uses the two units \(\pm1\) directly.
Thus \(H'\) is bounded independently of \(N\).
The lower bound for \(h(J(z'))\) in
Lemma~\ref{lem:rejectheight131} now bounds \(d'\)
independently of \(N\). For sufficiently large \(N\)
the denominator of \(t'\) uses only old primes.
At each fresh prime both \(g(t')\) and \(M(t')\)
are then units. The formulas for \(Z',V'\) show that
the entry was already on the old list.

For the permutation case, the tests at \(\lambda,p\)
still imply \(z'=z_0\). Hence \(f(t')/f(t)=Z'/Z_0\).
At all primes outside the enlarged support and \(A\),
the two sides have order zero. At primes of \(A\), both
\(F(t')\) and \(F(t)\) have the order of two, because
their arguments are locally integral and \(4A\mid\beta\).
It follows that \(F_{t'}/F_t\) has order zero at every
prime outside the enlarged support. At the primes within
it neither numerator has a prime divisor, so
\(F_{t'}=F_t\). The pair of \(t'\) was therefore included
in the finite list above. The divisibility of the reduced
numerator of \(J(z')\) by \(pG_{t'}^{2000}\), together
with \eqref{eq:rejectv131}, gives \(G_{t'}\mid G_t\).
Lemma~\ref{lem:twonorm131} now forces \(t'=t\), recovering
the designated witnesses. This proves the step with the
enlarged comparison, including the terminating search.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:reject131}]
Use the schedule of Theorem~\ref{th:geom131} and the
choice of imaginary quadratic fields in
Corollary~\ref{cor:imag131}. At each integer request
use Lemma~\ref{lem:rejectstep131}, comparing the lists
over the two rational localisations with the input
also allowed to range over each ring. Every triple over
the resulting rational localisation occurs at a finite
stage, so all have ordinary integer input. The assertion
for all \(U\subseteq S\) follows again from the reduced
denominator of \(V\).

Finally take any entry over
\(\mathcal O_K[U^{-1}]\) with \(K=K_j\), initially allowing
\(t\) to belong to this larger ring as well.
The divisibilities \eqref{eq:divide131} still hold by
evaluation of integer polynomial identities. The factors
\(F(t),G(t)\) are nonzero since they reduce to two and
one respectively at every prime above \(\lambda\).
The proof of Corollary~\ref{cor:imag131} that \(z\) is
rational only uses the valuation bounds on \(Z,Z+g(t)\)
outside \(U\), divisibility of \(g(t)\) by \(\lambda\)
and inertness. These all hold before descent of \(t\).

Now \(F(t)/\overline{F(t)}\) is an ordinary unit.
At primes above \(U\) this follows by inertness.
At primes outside \(U\) and \(A\), \(Z\) and \(\overline Z\)
are units and the assertion follows by conjugating
\[
                         z-1=A\Delta F(t)^3/Z ,
\]
using \(z\in\Q\). At primes above \(A\),
\(F(t)/2=1+\beta t+(\beta t)^2/2\) is a local unit
congruent to one, since \(4A\mid\beta\). This covers all
places needed for the unit assertion. At \(\lambda\)
the quotient reduces to one, so the same norm bound as
in Corollary~\ref{cor:imag131} forces
\(F(t)=\overline{F(t)}\). Hence either \(t=\bar t\)
or \(t+\bar t=-2/\beta\). The latter cannot belong to
\(\Z[U^{-1}]\) since \(4\mid\beta\) and \(2\notin U\).
Consequently \(t\) is rational and the formulas for
\(Z,V\) give rational witnesses too. Intersecting with
\(\Q\) and applying the first part of the proof finishes
the argument for the full ring and every intermediate ring.
\end{proof}

\subsection{A polynomial for arbitrary tuples}
\label{sec:tuple131}

For this subsection take
\[
            Q_0=8\prod_{\substack{3\le q\le53\\
                                     q\ {\rm prime}}} q,
              \qquad c\equiv3\bmod8
\]
throughout the construction of Theorem~\ref{th:reject131},
with \(\Delta,p,\beta\) and their dependent constants
chosen as before in that order. The condition on \(c\)
replaces \(c\equiv3\bmod4\). This change only strengthens
the congruence at two. The odd modulus \(M\) is still
coprime to \(Q_0\), the forms are all three modulo eight
since \(Q_0\mid f\) at every integer request, and they
are still admissible. The further progressions of
Lemma~\ref{lem:rejectstep131} preserve this congruence.
The proof of Corollary~\ref{cor:imag131} uses only that
the selected primes are three modulo four, and all height
and coprimality arguments continue to apply. In particular
the same polynomial after this fixed change and the same
construction now give \(q\equiv3\bmod8\) for every \(q\in S\).

\begin{lemma}\label{lem:tuple131}
Put
\[
  a=(5X+1)^8,\qquad b=(5Y+1)^8,\qquad
  H=(a+b)(a+256b),\qquad L(X,Y)=10H^2+a .
\]
The polynomial \(L\) has total degree \(32\) and is injective
on \(\Z^2\). For every \(K=K_j\) in
Corollary~\ref{cor:imag131} and \(U\subseteq S\),
\[
     X,Y\in\mathcal O_K[U^{-1}],\quad L(X,Y)\in\Z
                           \quad\Longrightarrow\quad X,Y\in\Z .
\]
\end{lemma}

\begin{proof}
For integral inputs \(a,b\) are positive integers and
\(0<a\le H\). The intervals
\([10H^2,10H^2+H]\) are disjoint for distinct positive
integers \(H\), so \(L\) determines \(H\) and \(a\).
Then \(H\) is strictly increasing in \(b>0\). Finally
\(x\mapsto(5x+1)^8\) is injective on \(\Z\), as an
opposite sign would require \(5\mid2\).

Now let \(L(X,Y)\in\Z\) with localised inputs.
At \(q\in U\) the prime is inert and the residue field
has order \(q^2\). Since \(q\equiv3\bmod8\),
\(v_2(q^2-1)=3\), so \(-1\) is not an eighth power
in that field. Write \(x=5X+1,\ y=5Y+1\).
At the prime above \(q\) put \(m=\min(v(x),v(y))\).
If \(m<0\), both \(x^8+y^8\) and \(x^8+(2y)^8\)
have exact order \(8m\) by this residue field test.
Consequently \(v(10H^2)=32m<8m\le v(a)\), contradicting
the integrality of \(L\). As \(q\) divides neither two
nor five, this proves \(X,Y\in\mathcal O_K\).

Use the complex absolute value on \(K\). Every nonzero
algebraic integer of \(K\) has absolute value at least
one. Both \(A_1=a+b\) and \(A_2=a+256b\) reduce to two
modulo five. Thus they are nonzero, and
\[
         |a|=\frac{|256 A_1-A_2|}{255}
                   \le\frac{257}{255}|H| .
\]
If \(H^2\ne\overline H^2\), both \(H-\overline H\)
and \(H+\overline H\) have absolute value at least one,
and the larger has absolute value at least \(|H|\).
Hence
\[
            10|H^2-\overline H^2|
               \ \ge\ 10|H|\ >\ 2|a|
               \ \ge\ |a-\bar a|,
\]
contrary to \(L=\overline L\).
We obtain \(H^2=\overline H^2\) and \(a=\bar a\).
Since \(H\equiv4\bmod5\), we cannot have
\(H=-\overline H\), so \(H=\overline H\).
Subtracting the conjugate of \(H=a^2+257ab+256b^2\)
gives
\[
        (b-\bar b)\big(257a+256(b+\bar b)\big)=0 .
\]
The second factor reduces to \(769\not\equiv0\bmod5\),
so \(b=\bar b\). Now \(x/\bar x\) and \(y/\bar y\)
are roots of unity reducing to one at every prime above
five. For a nontrivial such root \(\zeta\), the nonzero
integer \(N_{K/\Q}(1-\zeta)\) would be at most four and
divisible by five. Thus \(x,y\) are rational and
\(X,Y\in\Z\).
\end{proof}

\begin{corollary}\label{cor:tuple131}
For a given sparsity function \(B\) one recursive support
\(S\), one sequence of fields \(K_j\) as in
Corollary~\ref{cor:imag131}, and one polynomial \(P_*\)
as in Theorem~\ref{th:reject131} suffice for every program
on ordinary integer tuples of positive arity.
For each arity \(r\ge1\) and program index \(i\) there is
an effectively given polynomial \(I_{r,i}\in\Z[X_1,\ldots,X_r]\)
of degree at most \(32^{\lceil\log_2 r\rceil}\) such that
over every ring
\[
              \Z[S^{-1}]\subseteq R
                      \subseteq\mathcal O_{K_j}[S^{-1}]
\]
the number of solutions in \(R^2\) of
\[
                   P_*(I_{r,i}(\mathbf X),Z,V)=0
\]
is the number of distinct outputs of program \(i\) on
\(\mathbf X\in\Z^r\), and is zero for
\(\mathbf X\in R^r\setminus\Z^r\). The description of
the witnesses in Theorem~\ref{th:geom131} holds throughout.
\end{corollary}

\begin{proof}
Pad the tuple by zeros to the next power of two and
apply \(L\) in a balanced binary tree, leaving a single
input unchanged for \(r=1\). Denote the resulting
polynomial by \(T_r\). Its degree has the stated bound,
it is injective on integral tuples, and an integral value
forces all inputs to be integral by repeated application
of Lemma~\ref{lem:tuple131}.
Use any computable pairing of the two discrete indices
\(r,i\) into an integer \(m\ge0\), injective in the pair.
Set
\[
                     I_{r,i}=2^m(2T_r+1).
\]
If this value is an integer for localised inputs, then
\(T_r\) is rational with denominator a power of two.
Since \(2\notin S\), this implies \(T_r\in\Z\).
For integral inputs the exact order at two recovers
\(m\), so the codes for all programs and all arities
are disjoint. Enumerate the relation consisting of
\((I_{r,i}(\mathbf X),a)\) whenever \(a\) is the code
of a distinct output at an integral tuple \(\mathbf X\).
Theorem~\ref{th:reject131} for this one relation proves
the assertion.
\end{proof}
\section{Which denominator conditions use only one extra integer?}
\label{sec:smooth132}

The curves in Theorems~\ref{th:geom131} and
\ref{th:reject131} have one integral coordinate and a second
coordinate whose reduced denominator has two prime divisors.
A direct approach to removing the localisation would be to
test the permitted denominator by a polynomial equation with
one additional integer. We classify the prime sets for which
this test is possible. The distinction between positive and
signed denominators matters.

For any set of primes \(S\), let
\[
  D_S=\{d\in\Z_{>0}:\text{every prime divisor of }d
                       \text{ belongs to }S\},\qquad
  D_S^\pm=D_S\cup(-D_S).
\]
Both sets exclude zero and \(1\in D_S\), including for
\(S=\varnothing\). For \(F\in\Z[D,Y]\), write
\[
             I_F=\{d\in\Z:\exists y\in\Z,\ F(d,y)=0\}.
\]

\begin{theorem}\label{th:smooth132}
The following classifications hold without a computability
assumption on \(S\).
\begin{enumerate}
\item \(I_F=D_S\) for some \(F\) if and only if \(S\) is empty.
\item \(I_F=D_S^\pm\) for some \(F\) if and only if \(S\) is
empty or its complement in the primes is finite and nonempty.
\end{enumerate}
\end{theorem}

The test in the first assertion is required to reject negative
integers as well as zero. A version with the positive domain
promised in advance is given below.

\subsection{Projection from an integral plane curve}

The following consequence of Siegel's theorem gives the
growth information we need. We include details of the
parametrisations to keep track of the signs and of any
exceptional values. Compare the argument over number
fields in Theorem~\textup{M\,80.1}.

\begin{lemma}\label{lem:projection132}
Let \(F\in\Z[D,Y]\) be nonzero. Apart from a finite set,
\(I_F\) is a finite union of sets of the following two kinds.
\begin{enumerate}
\item Values \(P(n)\), \(n\in\Z\), for nonconstant
\(P\in\Q[X]\) taking integer values on \(\Z\).
\item Values \(P(\epsilon^n)\), \(n\in\Z\), where
\(\epsilon>1\) is a norm-one unit in a real quadratic field
\(K\) and
\[
       P(T)=\sum_{i=-r}^r a_iT^i,\qquad
       a_i\in K,\quad a_{-i}=\overline{a_i},
       \quad a_r\ne0,\quad r\ge1 .
\]
Here the bar denotes the nontrivial conjugation of \(K\)
and all displayed values are integers.
\end{enumerate}
Every set included in this union is contained entirely in
\(I_F\). The numbers of distinct values in \([-X,X]\) are
respectively \(\asymp X^{1/\deg P}\) and \(\asymp\log X\)
as \(X\to\infty\).
\end{lemma}

\begin{proof}
Pass to geometrically irreducible components with infinite
projection. If a component is not defined over \(\Q\), its
rational points lie in its finite intersection with a
distinct conjugate. Discard also singular and intersection
points for now. For each remaining component the smooth
projective model has a rational point. By Siegel's theorem
\cite[\S1]{ABP} it has genus zero and at most two geometric
points above the line at infinity. Thus it is
\(\mathbf P^1_\Q\), and the affine normalisation is obtained
by removing one or two points.

If one point is removed, take it to infinity. The coordinate
functions \(D,Y\) are polynomials over \(\Q\) in the
parameter \(t\), and \(D\) is nonconstant. For integrality
of \(D\), the denominators of the rational \(t\)'s are
bounded by a fixed divisor. Indeed clear the polynomial
coefficients once, then apply the rational root theorem to
the equation for \(t\) with \(D\) any integer. Writing
\(t=m/c\) for a common denominator \(c\), the two integrality
conditions are congruences on \(m\) modulo a fixed integer.
Each permitted residue class gives a polynomial of the first
kind, and all its values belong to \(I_F\) by the polynomial
identity for the component.

For two removed points take \(K=\Q\) if both are rational
and otherwise let \(K\) be their quadratic splitting field.
Over \(K\) take the points to zero and infinity by a parameter
\(t\). The two coordinates are Laurent polynomials in \(t\).
Both \(t\) and \(1/t\) are regular on the affine normalisation
and hence integral over the coordinate ring over \(K\).
Clearing the fixed denominators in the monic equations
gives an integer \(c>0\) such that \(ct,c/t\) are algebraic
integers at every integral point under consideration.
Thus \(t\) lies in finitely many cosets of
\(\mathcal O_K^\times\), since \((ct)\) divides \((c^2)\).
For \(K=\Q\) or \(K\) imaginary quadratic these give
only finitely many parameters.

In the remaining case conjugation acts on the parameter
function by \(t\mapsto a/t\) for some \(a\in\Q^\times\).
At rational points the parameters satisfy
\(t\bar t=a\), so we may use cosets of the norm-one units,
each represented by a parameter of a rational point.
Splitting off the finite torsion leaves finitely many
sequences \(t=t_0\epsilon^n\), \(n\in\Z\), by the unit
theorem. The coordinates at every such parameter are rational
by conjugation. More explicitly, after substituting
\(t_0 T\) the Laurent coefficients at opposite exponents
are conjugate since \(\bar t_0=a/t_0\). After clearing
the two Laurent polynomials by a fixed integer, integrality
of their rational values depends only on the class of
\(\epsilon^n\) in a finite unit group. Each permitted
progression of \(n\)'s gives the second kind of set, after
absorbing the initial power into \(t_0\) and replacing
\(\epsilon\) by a positive power. All its values come from
the curve, even if a parameter maps to a singular point.

The first growth bound follows by polynomial growth and
bounded multiplicity. In the second, the values have
absolute size \(\asymp\epsilon^{r|n|}\) on either tail,
and each value occurs at most \(2r\) times by clearing
negative exponents. This proves the bounds.
\end{proof}

\subsection{Testing the entire denominator set}

\begin{proof}[Proof of Theorem~\ref{th:smooth132}]
Both target sets omit zero, so \(F\) must be nonzero.
Suppose \(S\ne\varnothing\) and one of the equalities holds.
First we show that the decomposition of
Lemma~\ref{lem:projection132} must have a polynomial part.
If \(S\) contains distinct primes \(q_1,q_2\), the numbers
\(q_1^a q_2^b\le X\) with \(a,b\ge0\) alone contribute
\(\gg(\log X)^2\) distinct values. Finitely many sets of
the second kind do not suffice. If \(S=\{q\}\), a set
of the second kind cannot occur at all. The absolute ratios
of its consecutive nonzero values on the positive tail
would belong to \(q^\Z\) and tend to \(\epsilon^r\).
This is impossible since \(q^\Z\) is discrete in
\(\mathbb R_{>0}\) with no positive finite accumulation
point and a positive power of \(\epsilon>1\) cannot be
rational. Its conjugate is its reciprocal.

Let \(P(n)\) be a polynomial part. Every sufficiently large
prime splitting completely in the splitting field of \(P\)
divides some nonzero \(P(n)\). Indeed after clearing the
fixed denominators and excluding primes dividing the leading
coefficient, a linear factor exists modulo such a prime.
Choose an integer in its root class outside the finite set
of zeros of \(P\). Consequently \(S\) contains all these
primes. By the Chebotarev density theorem
\cite[Theorem~8.31]{Cheb51} their count up to \(X\) is
\(\gg X/\log X\). Since the target contains every prime
of \(S\), Lemma~\ref{lem:projection132} forces a polynomial
part of degree one. Such a part is a full progression
\(an+b\), \(a,b\in\Z,\ a\ne0\). It takes negative values,
which rules out \(D_S\). For \(D_S^\pm\) every prime
not dividing \(a\) belongs to \(S\), as it divides some
nonzero term of this progression.

There is one more issue when \(S\) contains every prime.
The target \(D_S^\pm\) would then be \(\Z\setminus\{0\}\).
Each linear progression in the decomposition must avoid zero
and therefore misses all multiples of its step. All progressions
together miss every multiple of the least common multiple
of their steps. The other parts have only \(O(\sqrt X)\)
values in \([-X,X]\), a contradiction.

If \(S=\varnothing\), use \(D-1\) or \(D^2-1\).
If the complement is finite and nonempty, let \(m>1\)
be its prime product. Then \(D_S^\pm\) consists precisely
of the integers coprime to \(m\), represented by
\[
                  \prod_{\substack{1\le b<m\\(b,m)=1}}
                            (D-b-mY)=0 .
\]
This proves both assertions.
\end{proof}

\begin{corollary}\label{cor:positive132}
If the condition on \(F\) is only
\(I_F\cap\Z_{>0}=D_S\), the possible sets \(S\) are
the empty set and the cofinite sets of primes, including
the set of all primes.
\end{corollary}

\begin{proof}
Discard any tails of the parametrisations on which the
values are negative and any finite set of positive exceptions.
A surviving infinite tail of the second kind still has
adjacent ratios tending to a positive irrational number.
On a surviving polynomial tail we can still choose a
positive value in every prescribed root class.
Thus the growth argument again forces a linear progression
when \(S\ne\varnothing\), and so \(S\) is cofinite.
This reasoning assumes \(F\ne0\). If \(F=0\) then \(S\)
is the full set. Conversely use the same equations as in
Theorem~\ref{th:smooth132} and take \(F=Y\) in the full case.
\end{proof}

\subsection{Preserving a coordinate of the two-prime construction}

\begin{corollary}\label{cor:blockproject132}
Use the explicit schedule of Theorem~\ref{th:geom131}
or Theorem~\ref{th:reject131} and the full support \(S\).
Suppose a fixed integer \(t\) has infinitely many outputs.
Neither the set of first coordinates of its points nor the
set of reduced denominators of their second coordinates can
equal \(I_F\) for any \(F\in\Z[D,Y]\). This remains true
if equality is required only at positive \(D\).
\end{corollary}

\begin{proof}
For each two-prime block the simultaneous prime step gives
\(Z=(A/d_{ij})P_i\ge P_i\), where \(A/d_{ij}\) is a
positive integer and \(P_i\) is a prime of this block.
The denominator is \(P_i P_j\). Each prime used after
\(m\) earlier primes exceeds \(2^{(m+2)^2}\).
Consequently each of the two sets has only
\(O(\sqrt{\log(2X)})\) values up to \(X\).
Both are infinite, since the primes of the successive
blocks tend to infinity. By Lemma~\ref{lem:projection132}
an infinite positive projection has at least
\(\gg\log X\) distinct values up to \(X\), using a tail
on which the values tend to positive infinity. This is
a contradiction.
\end{proof}

For a nonempty support from Theorem~\ref{th:geom131},
Corollary~\ref{cor:positive132} rules out testing arbitrary
positive denominators by one extra ordinary integer, even
before imposing the equations of the curve.
Corollary~\ref{cor:blockproject132} concerns the more limited
task of reproducing exactly the displayed projections on an
infinite fibre. These arguments do not preclude a construction
that preserves only existence, or one in which two additional
integer witnesses interact with the first coordinate.

\section[Simultaneous cyclotomic layers]{Two denominator primes in all layers of the cyclotomic tower at three}
\label{sec:tower133}

Write
\[
    L_m=\Q(\zeta_{3^{m+1}}),\qquad K_m=L_m^+,\qquad
    L_\infty=\bigcup_{m\ge0} L_m,\quad K_\infty=\bigcup_{m\ge0}K_m .
\]
For a ring \(D\) and a set of rational primes \(U\) put
\(D_U=D[U^{-1}]\). We retain the notation for the polynomial
and the two divisibilities of Section~\ref{sec:geom131}.
The following result concerns a single support for the whole
sequence of fields. We will also give a ring with fraction field
\(L_\infty\) on which the same equation works.

\begin{theorem}\label{th:tower133}
There is a fixed \(P_\circ(t,Z,V)\in\Z[t,Z,V]\), of degree
\(54\) in the two witnesses and linear in \(V\), with the
following property. Given a computably enumerable relation
\(\mathcal A\subseteq\Z\times\mathbb N\) and a sparsity bound
\(B\) as in Theorem~\ref{th:geom131}, one can construct a
recursive set \(S\) with both sparsity bounds of that theorem.
It is a disjoint union of pairs of primes \(B_{t,a}\), one for
each \((t,a)\in\mathcal A\). All primes in \(S\) are inert
in every \(L_m\). There are designated triples
\[
  (t,Z_{t,a},V_{t,a})\in\Z\times\Z_{>0}\times\Q_{>0},
  \qquad \operatorname{den}(V_{t,a})=\prod_{q\in B_{t,a}}q .
\]
For \(U\subseteq S\) denote by \(\mathcal D_U\) those triples
with \(B_{t,a}\subseteq U\).
\begin{enumerate}
\item For each \(m\) there is an effectively computable finite
set \(\mathcal E_m\) of triples, disjoint from \(\mathcal D_S\),
such that the entire zero set in \(((\mathcal O_{L_m})_U)^3\)
is
\[
                \mathcal D_U\ \cup\
       \big(\mathcal E_m\cap ((\mathcal O_{L_m})_U)^3\big).
\]
In particular, there is an effective integer \(b_m\) such
that for every \(b\ge b_m\) the substitution
\(t=2^b(2x+1)\) retains only designated triples on each ring
\(\Z_U\subseteq R\subseteq(\mathcal O_{L_m})_U\).
Every solution then has \(x\in\Z\).
\item There is a recursive subring \(\mathfrak D\) of \(\mathcal O_{L_\infty}\)
with fraction field \(L_\infty\), with
\[
           \mathfrak D[1/2]=\mathcal O_{L_\infty}[1/2],
\]
such that for every \(U\subseteq S\) and every ring
\(\Z_U\subseteq R\subseteq\mathfrak D_U\) the zero set of \(P_\circ\)
in \(R^3\) is exactly \(\mathcal D_U\). The integral closure
of \(\mathfrak D_U\) in its fraction field is
\((\mathcal O_{L_\infty})_U\).
\end{enumerate}
At each ordinary integer input the affine curve is a line
with two distinct rational points removed.
\end{theorem}

Part (i) allows the full localised ring of integers at each
finite level. Part (ii) imposes a restriction at two in the
infinite extension. We obtain no uniform bound on \(b_m\)
as \(m\) increases.

\subsection{The common congruences}

Use the construction of Theorem~\ref{th:reject131}, including
the enlargement of \(\beta\), with
\[
 Q_0=8\cdot9\prod_{\substack{5\le r\le53\\r\ {\rm prime}}}r,
 \qquad p\equiv2\bmod9 .
\]
Choose the prime \(p\) above the original lower bound, which
in particular gives \(p>2^{2D}+1\) for \(D=1431\) in
\eqref{eq:mods131}.
Take the resulting polynomial to be \(P_\circ\). Call a prime
permitted if it exceeds \(p\) and is three modulo eight and
two modulo nine. Choose the constant \(c\) in the prime forms
with these same two residues, one modulo all primes between
five and \(53\), and zero modulo \(M\). These conditions are
compatible for every integer request by \eqref{eq:mods131}.
Every value \(Q_0 M n+c+2^i f\) has both desired residues.
The choices of \(Q_0,p\) do not change the inverses or
polynomial identities used in \eqref{eq:divide131}.

Each permitted prime and \(p\) itself are inert in every
\(L_m\). In fact \(r\equiv2\bmod9\) gives
\(v_3(r^2-1)=1\), whence
\(v_3(r^{2\cdot3^j}-1)=1+j\) by the binomial expansion.
The order of \(r\) modulo \(3^{m+1}\) is \(2\cdot3^m\).
In particular the residue degree in \(K_m\) is the odd
integer \(d=3^m\). For permitted \(r\) the residue field of
\(K_m\) at \(r\) contains no square root of \(-1\).

\subsection{A finite list over the real field}

\begin{lemma}\label{lem:list133}
Fix \(m\), put \(K=K_m\), and let \(T\) be a finite set of
permitted primes. One can compute the finite list of all
triples in \(((\mathcal O_K)_T)^3\) satisfying \(P_\circ=0\).
The list is empty when \(T\) is empty. For fixed \(m\),
bounded \(\#T\) and primes in \(T\) at most \(N^{O(1)}\),
all the logarithmic heights of the triples and of
\(z=(Z+g(t))/Z\) are \(N^{o(1)}\) uniformly.
\end{lemma}

\begin{proof}
Inertness gives a unique expression \(t=n/a\), with
\(n\in\mathcal O_K\), \(a>0\) a rational integer supported
on \(T\), and \((n,a)=1\) as ideals. Define
\[
  F_t=(a+\beta n)^2+a^2,\qquad
  G_t=(\beta n)^2+a^2,\qquad g_t=A\Delta F_t^3 .
\]
Thus \(F(t)=F_t/a^2,\ G(t)=G_t/a^2\). Both numerators are
units at every permitted prime. At divisors of \(a\) this
uses primitivity, and elsewhere it follows from the residue
field test above. They are coprime, by the polynomial identity
for \(F,G\) in Section~\ref{sec:geom131} away from \(a\)
and primitivity at its divisors. At every real embedding
they are at least \(a^2\) and \(F_t\le3G_t\).

For a nonzero integral ideal \(\mathfrak a\) let
\(\ell(\mathfrak a)=d^{-1}\log N\mathfrak a\), and use the
same notation on nonzero algebraic integers via their
principal ideals. The valuations in \eqref{eq:divide131}
give, outside \(T\),
\[
  0\le \operatorname{ord}_{\mathfrak r}Z
    =\operatorname{ord}_{\mathfrak r}(Z+g(t))
    \le\operatorname{ord}_{\mathfrak r} A .
\]
Thus \(z\) is a \(T\)-unit and is one modulo every prime
above \(\lambda\). In particular \(J(z)\ne0\). The positive
divisor of \(J(z)\) contains the divisor of \(pG_t^{2000}\),
since \(Z\) is a unit there. With the absolute logarithmic
height \(H=h(z)\), the product formula gives
\[
   \log p+2000\ell(G_t)\le54H+2916\log 2,\qquad
                    \ell(g_t)<H/10-1 .
\]
Indeed the same factorwise estimate of \(h(J(z))\) as over
\(\Q\) holds at every place with its normalised weight, and
\(\ell(g_t)\le\log(27A\Delta)+3\ell(G_t)\).
The positive valuation mass of \(1-z\) off \(T\) at finite
places is at most \(\ell(g_t)\).

For \(T=\varnothing\), \(z\) is an ordinary unit. At the
unique prime above \(p\) it reduces to \(2^u\) for
\(u\in\{1,\ldots,53,-1431\}\). Since every automorphism
fixes that prime and the residue lies in the prime field,
\(\pm1=N_{K/\Q}(z)\equiv2^{ud}\bmod p\).
But \(3\nmid p-1\), so this forces \(2^{2u}\equiv1\bmod p\),
contradicting the size of \(p\).

Here are details for the height estimates when \(T\ne\varnothing\).
Write \(z\) as a product of powers of the rational primes in
\(T\), fundamental units of \(K\), and a final sign to
exponent one. The prime exponents satisfy
\(\sum_{r\in T}|e_r|\log r\le2H\) by inertness. After these
powers are removed the remaining unit has height \(O(H)\),
so its exponents are \(O_K(1+H)\) by the fixed logarithmic
lattice. For fixed \(T\) we have the effective bound
\[
 \sum_{v\mid T\ \text{or}\ v\mid\infty}
   \log^+ |1-z|_v^{-1} \ll_{K,T} \log(2+H),
\]
where the absolute values include their product formula
weights. Use Gy\H ory and Yu~\cite[Propositions 4 and 6]{GY133}
with the last exponent equal to one and with their \(B\)
a sufficiently large constant times \(2+H\).
The product differs from one. In Proposition 6 take
\(B_n=1,\ \delta=1/B\), so that the second term of the
maximum is bounded and the logarithm in the first is
\(O_{K,T}(\log(2+H))\). The last exponent has minimal
order at every prime. The sign may be \(+1\).
This proves an effective upper bound for \(H\) by applying
the estimate to
\(H-\log 2\le h((1-z)^{-1})\).

For the uniform assertion assume \(H\ge N^\epsilon\)
along a sequence for some fixed \(\epsilon>0\).
At the archimedean places the same Proposition 4 gives
\(O_K((1+\log N)^{O(1)}\log(2+H))=o(H)\) since the number
of bases is bounded and each height is \(O_K(1+\log N)\).
Its condition (21) holds for large \(N\) with the stated
choice of \(B\). Consequently
\[
 \frac H2\le
 \sum_{\mathfrak r\mid T}
   \max(0,\operatorname{ord}_{\mathfrak r}(1-z))\ell(\mathfrak r)
 \le 2H .
\]
This contradicts the number field determinant estimate in
the proof of \texttt{lem:ratio88} of~\cite{Curve130},
using the interpolation in \texttt{lem:heights88}.
More explicitly, choose \(C\) with
\(\sum_{\mathfrak r\mid T}\ell(\mathfrak r)\le C\log N\)
and take \(D_0=\lfloor H/(6C\log N)\rfloor\). Rounding
the positive orders in this sum down after division by
\(D_0\) gives an ideal of normalised logarithmic norm
comparable to \(\log N\). All bases with nonzero exponents
are units on this ideal and \(z\) is one modulo its
\(D_0\)-th power. Squaring removes the sign, with the sum
of base heights \(O_K(\log N)\), their exponent-weighted
sum \(O_K(H)\), and largest absolute exponent
\(\gg_K H/\log N\) by \(h(z^2)=2H\). These are precisely
the inputs from the rounding step onwards. The support of
\(1-z\) outside \(T\) does not enter that argument.

Finally, \(\ell(G_t)\) bounds \(2\log a\), and each
\(|\sigma n|\) is at most \(\exp(d\ell(G_t)/2)/\beta\).
These bounds give a finite enumeration by the integral
lattice, and \(h(t)=O_K(1+H)\). Enumerating \(z\) in the
given generators, recovering \(Z=g(t)/(z-1)\) and then
\(V\) from the defining linear equation, and checking the
ring conditions gives the effective list. The height
inequalities for these expressions give the remaining
uniform bounds.
\end{proof}
\subsection{Adding a pair at a fixed level}

\begin{lemma}\label{lem:pair133}
For \(m,T\) as above and any integer request \(t\), one can
effectively adjoin two permitted primes above any given
cutoff so that the entire list of Lemma~\ref{lem:list133}
acquires exactly one entry. It has the requested input,
positive ordinary integer \(Z\), and positive rational \(V\)
with reduced denominator the product of the new primes.
\end{lemma}

\begin{proof}
We work at the fixed level \(K=K_m\), allowing all comparison
inputs in the localised ring. In place of the finite list of
two-square representations in Lemma~\ref{lem:rejectstep131}
form the list of all \(t'=n/a\) as in Lemma~\ref{lem:list133}
with denominator supported on arbitrary permitted primes
and
\begin{equation}\label{eq:ideals133}
                    (F_{t'})=(F_t)
                     \quad\text{in }\mathcal O_K .
\end{equation}
It is finite and computable. The norm of \(F_{t'}\) is
\(F_t^d\), and every real embedding of \(F_{t'}\) is at
least \(a^2\ge1\). This bounds \(a\) and every embedding
of \(n\). Include in \(\mathcal P\) each rational prime
below a divisor of \(G_{t'}\) in this list. The request
itself is on the list. No \(r\in\mathcal P\) divides
\(\beta F_t\), by coprimality and \eqref{eq:ideals133}.
In particular \(r>54^3\). Also \(r\equiv1\bmod4\),
since \(-1\) is a square in the residue field at a divisor
of \(G_{t'}\), and the residue degree divides \(3^m\).
Here \(a\) is a unit at the divisor, by primitivity.

Use the forms \(L_i\) with the common residue \(c\) chosen
above. Impose \eqref{eq:rejectv131} for every \(r\in\mathcal P\)
with \(q\) there replaced by \(r\). This is possible by
exactly the rational congruences of Lemma~\ref{lem:rejectstep131}.
The relevant primes avoid \(\beta F_t\), the roots of \(J\)
are distinct there, and \(54+54\binom{54}{2}<r\).
At a divisor of \(G_t\) one specifies the exact order of the
common unshifted term as in that lemma. The fixed progression
again gives \(N^{1-o(1)}\) choices at scale \(N\) with two
prime values by Lemma~\ref{lem:geomstep131}, since the
forms are units at every prime of the new multiplier.
Use the designated point of that lemma, with selected
indices \(i<j\), primes \(P_i,P_j\), \(z_0=P_j/P_i\),
and \(T'=T\cup\{P_i,P_j\}\).

Consider any point on the new list and denote its data by
\(t',Z',V',z'\). The valuations of \(Z'/A\) and \(z'\)
off \(T'\) are supported above \(A\), with bounded orders.
At the two new primes the prime ideals are generated by
the rational primes themselves. Consequently
\[
       Z'/A=c_1 P_i^{a_1}P_j^{a_2},\qquad
       z'=c_2 P_i^{b_1}P_j^{b_2}
\]
with \(N^{o(1)}\) possible tuples of exponents and
coefficients in \(K\), of absolute exponents and logarithmic
heights \(N^{o(1)}\). Indeed after dividing off the two
new prime powers the coefficients are units on a fixed
finite support, and a fixed basis modulo torsion bounds
their exponents linearly in their heights. We use
Lemma~\ref{lem:list133} with the level and old support held
fixed throughout the search.

View these expressions as rational functions
\(\mathcal X,\mathcal Z\) of \(U=P_j\) with \(P_i=U-h\),
where \(h=(2^j-2^i)f(t)>0\) is fixed. Necessarily
\[
           \mathcal X(\mathcal Z-1)/\Delta=F(t')^3
                              \quad\text{in }K .
\]
If \(\mathcal Z\) is nonconstant and is not a permutation
of \(0,1,\infty\) applied to \(U/(U-h)\), this accounts
for only \(O(N^{4/5+o(1)})\) possible \(U\) in total.
Here is the number field version of the sieve. Use rational
primes \(r\equiv1\bmod 3^{m+1}\) in
\([N^{1/5},2N^{1/5}]\), choosing one prime above each.
They split completely, so the residue field is \(\mathbf F_r\).
Discard primes dividing \(h\Delta\), any divisor of a
coefficient \(c_i\), and, in degree one, divisors of the
nonzero difference from one of the remaining endpoint value
of \(\mathcal Z\). This costs \(N^{o(1)}\) primes per tuple
by the fixed field degree and height bounds.
All degrees and exponents in absolute value are then
smaller than \(r\) for large \(N\). The reductions keep
their degrees since \(0,h,\infty\) stay distinct.

Over the algebraic closure of this residue field there is
a preimage of one under \(\mathcal Z\) outside
\(0,h,\infty\). Otherwise the three fibres of \(0,1,\infty\)
would use at most three points, forcing degree one by
Riemann--Hurwitz and then an excluded permutation.
At such a preimage the multiplicity is one or two by
the logarithmic derivative \(b_1/(U-h)+b_2/U\).
The factor \(\mathcal X\) is a unit there. Thus the cubic
root cover of \(\mathcal X(\mathcal Z-1)/\Delta\) is
geometrically integral, and has genus \(N^{o(1)}\)
by Riemann--Hurwitz. The Hasse--Weil bound permits at
most half of all residues of \(U\) for large \(N\).
Indeed away from the \(N^{o(1)}\) zeros, poles and
endpoints, each nonzero cube contributes three points.
A value that is a cube in \(K\) and a unit at the chosen
place reduces to such a cube. The number \(J_0\) of test
primes is \(\gg_m N^{1/5}/\log N\) by the prime number
theorem in progressions. Centre the indicator of each
allowed set by subtracting its mean. The sum of these
indicators is at least \(J_0/2\) on solutions and has second
moment \(O(NJ_0+J_0^2 N^{2/5})\) over the interval of
length \(O(N)\), since each off-diagonal term has zero
sum over a full joint period. This proves the claimed
bound even after summing over the tuples.

For constant \(\mathcal Z\), exclude candidates for which
a new prime divides the positive divisor of \(1-z'\) for
any of the possible old units \(z'\ne1\). This costs
\(N^{o(1)}\) choices by their heights, since a specified
prime in either position determines the argument of the
forms. At the remaining candidates the two new places
contribute zero to the positive valuation mass of \(1-z'\).
The fixed-support logarithmic estimate in
Lemma~\ref{lem:list133}, applied just to the old unit group,
gives
\[
  h(z')-\log 2\le h(z')/10+C_{K,T}\log(2+h(z')).
\]
For a finite unit group one simply uses its bounded height.
Thus the denominator of \(t'\) is bounded independently of
\(N\), by the bound on \(\ell(G_{t'})\). Both \(g(t')\)
and \(M(t')\) are then units at the new primes, so the
formulas for \(Z',V'\) show that the point was already
on the old list.

For a permutation, reduction at \(\lambda\) leaves just
\(z_0\) and \(1/z_0\), and the roots of \(J\bmod p\)
exclude \(1/z_0\) as in Lemma~\ref{lem:geomstep131}.
Hence \(z'=z_0\) and
\[
                 F(t')^3/F(t)^3=Z'/Z_0 .
\]
At primes outside \(T'\) and \(A\) the right hand side
is a unit. At primes above \(A\) both values of \(F\)
have the order of two because \(4A\mid\beta\).
The cleared numerators are units on \(T'\), proving
\eqref{eq:ideals133}. Our input \(t'\) was therefore on the
initial finite list. By \eqref{eq:rejectv131}, the divisibility
of \(J(z_0)\) at primes of \(G_{t'}\) now gives
\(G_{t'}\mid G_t\) in \(\mathcal O_K\). This uses the same
ramification multiplier on the two rational quantities in
\eqref{eq:rejectv131} at each place above \(r\).

The remaining unit ambiguity disappears on taking a ratio.
The algebraic integer
\[
             \eta=\frac{G_t F_{t'}}{G_{t'}F_t}
\]
satisfies \(\eta\equiv1\bmod(\beta/2)\) in \(\mathcal O_K\).
Indeed \(F_{t'}\equiv2a^2,\ G_{t'}\equiv a^2\bmod\beta\),
and \(G_{t'}\) and \(F_t/2\) are units modulo \(\beta/2\).
At every real embedding \(G_{t'}/F_{t'}\) lies between
\((3-\sqrt5)/2\) and \((3+\sqrt5)/2\), by the two eigenvalues
in Lemma~\ref{lem:twonorm131}. The same holds at \(t\),
so \(0<\sigma\eta<7\). If \(\eta\ne1\) its difference
from one has absolute norm less than \(7^d\) and at least
\((\beta/2)^d\), a contradiction. Thus
\[
                     G(t')/F(t')=G(t)/F(t).
\]
After cross multiplication this is a nonzero polynomial
equation of degree at most two in \(t'\) with a rational
root \(t\). Hence \(t'\) is rational. Its presentation
\(n/a\) is now the reduced rational one. The positive
rational integers \(F_{t'},F_t\) are equal by
\eqref{eq:ideals133}, and \(G_{t'}\mid G_t\) holds over
\(\Z\). Lemma~\ref{lem:twonorm131} gives \(t'=t\).
The two witnesses are consequently the designated ones.

Summing over the finitely many choices of \(i,j\) leaves
a power saving against the prime count. The search can
compare complete finite lists, so no effective threshold
in the asymptotic argument is required.
\end{proof}
\subsection{Descent and the order at two}

\begin{lemma}\label{lem:cm133}
For all \(m\) and any set \(T\) of permitted primes, the
solution triples over \((\mathcal O_{L_m})_T\) and over
\((\mathcal O_{K_m})_T\) coincide.
\end{lemma}
\begin{proof}
Use a bar for complex conjugation. At each inverted prime
the unique place is fixed by conjugation. Outside these
primes \(z\) is a unit by \eqref{eq:divide131}. Therefore
\(z/\bar z\) is an ordinary unit. It has modulus one at
every complex embedding and is one at every residue field
above \(\lambda\). Since \(\lambda\) is unramified, a
nonzero difference from one would have absolute norm at
least \(\lambda^{[L_m:\Q]}\) and at most \(2^{[L_m:\Q]}\).
Thus \(z=\bar z\).

The quotient \(F(t)/\overline{F(t)}\) is likewise an
ordinary unit. This follows at inverted places from
inertness, at places above \(A\) from
\(F(t)/2=1+\beta t+(\beta t)^2/2\), and elsewhere from
\(z-1=A\Delta F(t)^3/Z\), since both \(Z,\bar Z\)
are units there. Both \(F(t)\) and its conjugate reduce
to two at \(\lambda\). The same norm argument shows
\(F(t)=\overline{F(t)}\). Either \(t=\bar t\) or
\(t+\bar t=-2/\beta\). The second alternative contradicts
integrality above two. It follows that \(t\), then \(Z\),
then \(V\) belong to the localised real subfield.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:tower133}]
Use the enumeration schedule of Theorem~\ref{th:geom131},
numbering rounds from one. Let \(T_m\) denote the support
after round \(m\) and \(T_0=\varnothing\). In round \(m\)
perform the search of Lemma~\ref{lem:pair133} at level \(m\)
for the next waiting request, or do nothing if none is
waiting. Impose the cutoffs from Theorem~\ref{th:geom131}
to obtain the two sparsity bounds and recursiveness.
By Lemma~\ref{lem:cm133} the comparison also holds over
the full field \(L_m\).

For fixed \(m\), all later stages add only their designated
point over \(L_m\). Indeed at a stage \(j>m\) any new point
over \(L_m\) is a point over the larger field \(L_j\).
If it was already present over \(L_j\) before that stage,
it was present over \(L_m\) as well by intersection of the
localised integer rings. The designated point is rational
and has both new denominator primes. Consequently one
obtains \(\mathcal E_m\) by listing all points at level
\(m\) on \(T_m\) and removing those already designated.
This gives the assertion over \(S\), since every triple
uses finitely many denominators. Restriction to \(U\)
gives the stated formula.

At each place above two the order of \(2^b(2x+1)\)
for localised \(x\) is exactly \(b\), since two is
unramified. Take \(b_m\ge0\) larger than the orders at
one such place of all nonzero inputs in \(\mathcal E_m\).
A zero input is impossible in the substitution, since
\(-1/2\) is excluded. Thus \(t\) must be an ordinary
integer and \(x\), a rational number with only two
possible as denominator prime, is also integral.
The resulting witnesses lie in \(\Z_U\).

For the infinite extension start with \(\mathfrak D_0=\mathcal O_{L_0}\).
The list at \(T_0\) is empty by Lemmas~\ref{lem:list133}
and~\ref{lem:cm133}. Before round \(m\ge1\), compute
the list over \((\mathcal O_{L_m})_{T_{m-1}}\).
For each point not defined over \(L_{m-1}\), choose a
coordinate \(y\) and
\(\tau\in\operatorname{Gal}(L_m/L_{m-1})\) with
\(\tau y-y\ne0\). At one place above two record its
order. Choose strictly increasing positive integers \(e_m\)
so that \(e_m\) exceeds all orders recorded in this round.
Set
\[
         \mathfrak D_m=\mathfrak D_{m-1}+2^{e_m}\mathcal O_{L_m},\qquad
         \mathfrak D=\bigcup_m \mathfrak D_m .
\]
These are rings, and \(\mathfrak D_m\cap L_{m-1}=\mathfrak D_{m-1}\) because
\(\mathfrak D_{m-1}\) contains \(2^{e_m}\mathcal O_{L_{m-1}}\).
This intersection identity survives localisation at any
set of permitted primes, by clearing denominators.
Every coordinate in \((\mathfrak D_m)_{T_{m-1}}\) has its difference
from each relative conjugate divisible by \(2^{e_m}\).
Thus the only old-support points in that ring are the
previous ones. Adding the new primes in round \(m\) adds
exactly the designated point if there is a request.
Induction, followed by passage to the union, proves (ii).
Indeed each triple over \(\mathfrak D_S\) belongs to some
\(((\mathfrak D_m)_{T_m})^3\). The assertion for \(U\) and intermediate
rings uses the exact reduced denominators as before.

Every \(\mathfrak D_m\) is given by a full integral lattice, and the
intersection identities make membership in \(\mathfrak D\) recursive
in the usual presentation of the cyclotomic union by levels.
The same holds for \(\mathfrak D_S\). At a finite level, express
an element in a \(\Z\)-basis of \(\mathfrak D_m\) and test the prime
divisors of the denominators of the rational coordinates.
The inclusion of \(2^{e_m}\mathcal O_{L_m}\) gives the
equality after inverting two. Finally, every element of
\((\mathcal O_{L_\infty})_U\) is integral over \(\Z_U\),
and an element integral over \(\mathfrak D_U\) belongs to this
integrally closed ring. This identifies the integral closure.
The geometric assertion follows from the same nonzero
values at the two poles as in Theorem~\ref{th:geom131}.
\end{proof}

\subsection{One support for all programs}

\begin{corollary}\label{cor:program133}
For a given sparsity bound one can choose \(S,\mathfrak D,P_\circ\)
once, independently of the program and the finite level.
For each program on one integer input, counting its distinct
outputs, an effective affine substitution in \(t\) gives
those counts with two unrestricted witnesses on every ring
between \(\Z_S\) and \(\mathfrak D_S\), rejecting all other inputs.
A second affine substitution, computable from the program
and \(m\), works on every ring between \(\Z_S\) and
\((\mathcal O_{L_m})_S\).

For a program on \(r\ge1\) integer inputs the same statements
hold with the respective upper rings replaced by their
intersections with \(K_\infty\) and \(K_m\).
In that case the input polynomial has degree at most
\(4^{\lceil\log_2 r\rceil}\).
All witness assertions of Theorem~\ref{th:tower133} persist.
In particular, solvability in two variables with integer
coefficients is undecidable over each indicated ring.
\end{corollary}

\begin{proof}
For two inputs define
\[
       a=(5X+1)^2,\quad b=(5Y+1)^2,\quad
            H=a+b,\qquad W(X,Y)=H^2+a .
\]
Over the ordinary integers \(W\) is injective. Its value
lies in \([H^2,H^2+H]\), the intervals for nonnegative
integral \(H\) are disjoint, and the squares recover their
inputs since \(5\nmid2\).
Suppose \(X,Y\in(\mathcal O_{K_m})_S\) and \(W(X,Y)\in\Z\).
At a place over \(q\in S\) the residue field has odd
degree over \(\mathbf F_q\). If
\(v=\min(\operatorname{ord}(5X+1),\operatorname{ord}(5Y+1))<0\),
then \(\operatorname{ord}(H)=2v\) by nonsquareness of
\(-1\), giving \(\operatorname{ord}(W)=4v\), impossible.
Thus \(X,Y\) are algebraic integers. At every real embedding
we have \(0\le a\le H\). It follows that
\[
                 \sqrt W-\tfrac12 < H\le\sqrt W
\]
there. For any conjugation of \(K_m\) the difference of
\(H\) and its conjugate is an algebraic integer of absolute
value below one at all embeddings, hence zero. Thus
\(H,a,b\) are rational. A field of odd degree contains no
quadratic subfield, so \(X,Y\) are ordinary integers.
The argument also works over the union, by choosing a
finite level containing the inputs.

Combine \(r\) inputs by \(W\) in a balanced binary tree,
padding with zeros to the next power of two. Write the
result as \(W_r\), with \(W_1(X)=X\).
Choose a computable bijection between triples
\((r,i,j)\), with \(r\ge1\), \(i,j\ge0\), and integers
\(b\ge0\). For every \(j\) enumerate into \(\mathcal A\)
the pairs
\[
                  \big(2^b(2W_r(\mathbf x)+1),a\big)
\]
when program \(i\) on \(\mathbf x\in\Z^r\) prints output
\(a\), using integer codes for its outputs. The order at
two and injectivity distinguish all inputs and indices.
Apply Theorem~\ref{th:tower133} to this one relation.
For the ring \(\mathfrak D_S\) one may use \(j=0\). At finite level
\(m\) choose any \(j\) giving \(b\ge b_m\), possible
since there are infinitely many such codes. The computation
of \(b_m\) uses just the first \(m\) rounds for the relation
already defined, which enumerates all \(j\) independently
of these bounds. An integral value of the substituted
parameter first forces \(W_r\) integral by the exclusion of
two, and the preceding argument descends the tree.
On one input this last step uses no real-field assumption.
The number of witnesses is exactly the claimed cardinality.
A program with one output on a computably enumerable
undecidable set and none off it proves the last assertion.
\end{proof}

In these reductions only the two witnesses are quantified.
They already range over the whole ring in question.
The empty support gives no points, and the theorem does
not imply undecidability over the ordinary integers or
over the integral closure at the infinite level.

\section[Counting on smooth rational surfaces]{Counting on smooth rational surfaces with integral points at every prime}
\label{sec:surface133}

The real and complex layers admit the same three-variable
family. Its first coordinate can record a prescribed integer.
At a negative instance the surface still has rational points
integral and smooth at any finite list of primes simultaneously.

\begin{theorem}\label{th:surface133}
Choose one recursive support \(S\) satisfying the two sparsity
bounds of Theorem~\ref{th:tower133}. It and the ring
\(\mathfrak D\) there can be constructed so the following
holds for all computably enumerable relations
\[
                     \mathcal B\subseteq\Z^r\times\Z\times\mathbb N
                     \qquad(r\ge1).
\]
There is an effective polynomial
\(F(\mathbf e,X,Z,V)\) over \(\Z\) for each such relation.
One choice works simultaneously for every
\(\Z_S\subseteq R\subseteq\mathfrak D_S\).
For each finite \(m\) a second choice, computable from \(m\)
and the relation, works simultaneously for every
\(\Z_S\subseteq R\subseteq(\mathcal O_{L_m})_S\).
The choices differ only in the exponent of two in an affine
change of the input to \(P_\circ\).
For every \(\mathbf e\in\Z^r\) the following hold.
\begin{enumerate}
\item The entire solution set of \(F(\mathbf e,X,Z,V)=0\)
in \(R^3\) consists of exactly one triple
\((x,Z_{\mathbf e,x,j},V_{\mathbf e,x,j})\) per
\((\mathbf e,x,j)\in\mathcal B\). The first coordinate
is the specified integer \(x\), the second a positive
integer, the third a positive rational with reduced
denominator the product of two distinct primes in \(S\).
The pairs of primes are disjoint for distinct entries.
\item The surface is smooth, geometrically integral and
rational over \(\Q\). The polynomial is linear in \(V\)
and has degree \(54\) in \((Z,V)\).
\item For every finite set of rational primes there is
a Zariski dense set of rational points simultaneously
integral and smooth on reduction at those primes. One can
prescribe the integer first coordinate and still obtain
infinitely many such points on that fibre.
In particular the surface has a smooth integral point
at every finite place of every finite number field and
has points at every infinite place.
\end{enumerate}
\end{theorem}

\begin{proof}
We first give a polynomial encoding that controls one
unrestricted variable in the complex fields. For an ordinary
integer \(h\) put
\[
  a=(5h+1)^2,\qquad H=(a+1)(5X+1),\qquad W(h,X)=H^2+a .
\]
This is injective on \(\Z^2\). Indeed \(0<a<|H|\) at integer
arguments, so \(\lfloor\sqrt W\rfloor=|H|\). Then \(a\)
recovers \(h\) and \(|H|/(a+1)\) recovers \(X\), since the
two possible signs cannot both give one modulo five.

Suppose \(X\in(\mathcal O_{L_m})_S\) and \(W(h,X)\in\Z\).
Then \(y=5X+1\) has rational square. Each conjugate of
\(y\) in \(L_m\) is \(y\) or \(-y\). Both \(y\) and its
conjugate are one at all residue fields over five, excluding
the negative sign. Thus \(y\), and hence \(X\), is rational.
Now \(H^2\) integral gives \(H\in\Z\), and no \(q\in S\)
divides \(a+1\) because \(q\equiv3\bmod4\). Since also
\(5\notin S\), we have \(X\in\Z\). The argument applies
in the union by using any finite level containing \(X\).

Use the relation in Corollary~\ref{cor:program133}, which
includes every unary program with arbitrary padding indices.
Take \(h\) to be the integer tuple encoding \(W_r(\mathbf e)\)
of that corollary. A unary program can enumerate precisely
the outputs \(j\) on inputs \(W(h,x)\) belonging to the given
relation. For example it may run the enumerator of
\(\mathcal B\) and test the codes on appearance.
Choose \(b\) as in that corollary and set
\begin{equation}\label{eq:surface133}
  T=2^b(2W(h,X)+1),\qquad
  F(\mathbf e,X,Z,V)=P_\circ(T,Z,V).
\end{equation}
Theorem~\ref{th:tower133} forces \(W(h,X)\in\Z\)
at every solution. The preceding descent forces \(X\in\Z\),
so injectivity and the list of designated points give
exactly (i). In this statement the external parameters
\(\mathbf e\) are ordinary integers. All three quantified
coordinates range freely over \(R\).

For the geometry work over \(\overline{\Q}\), abbreviating
\(g=g(T), M=M(T)\) and using \(U_0,E,H(Z)\) from the
construction of \(P_\circ\), with \(H(Z)\) here denoting
the polynomial in \eqref{eq:mods131}. The equation is
\[
                       MZ(Z+g)V=U_0(Z).
\]
Its left coefficient and right side are coprime in
\(\overline{\Q}[X,Z]\). At \(Z=0,-g\) the value of \(U_0\)
is the nonzero constant \(A^2\). At a root of \(M(T)\) in
\(X\) we have \(EH_0=1\), so \(g\ne0\), and
\[
               U_0(Z)=A^2 E Z^{54}J(1+g/Z)
                         \qquad(Z\ne0)
\]
on that fibre. In particular \(U_0\) does not vanish
identically there. The linear equation is therefore
geometrically integral, and the graph off the zero set
of its left coefficient proves rationality. There the
\(V\)-derivative is nonzero. At all other points \(M=0\)
and the displayed expression has a simple zero in \(Z\),
since the roots of \(J\) are distinct and the change
\(Z\mapsto 1+g/Z\) has nonzero derivative. This proves
smoothness without any simplicity assumption on \(M(T)\).
The degree assertion follows already by specialising
\(X\) to an ordinary integer, where the degree is \(54\).

For the local assertion fix any integer \(X=x\), so that
\(T\) is an ordinary integer. At a given prime \(q\nmid M\)
choose \(Z\bmod q\) outside \(0,-g\), possible also at
two since \(2\mid g\). Then \(V\) on the graph is integral
at \(q\), with unit \(V\)-derivative. At \(q\mid M\) take
\[
                        Z\equiv g\bmod q^{v_q(M)}.
\]
Here \(q\) is odd, and \(A,E,g\) are units. The congruence
\(U_0(Z)\equiv A^2 E Z^{54}J(1+g/Z)\bmod M\)
at such places gives \(v_q(U_0(Z))\ge v_q(M)\) since
\(J(2)=0\). Also \(Z(Z+g)\) is a unit and \(J'(2)\)
is a unit. For \(q=p\) this last fact follows from the
size of \(p\). For \(q\mid G(T)\) it follows because
\(q\nmid\beta\), while every prime dividing
\((1-2^{1432})\prod_{u=2}^{53}(2^u-2)\) divides the
enlarged \(\beta\). Thus \(V\) is integral and the
\(Z\)-derivative is nonzero modulo \(q\).

Combine these finitely many prescriptions by the Chinese
remainder theorem. Infinitely many positive \(Z\) remain,
each giving a rational \(V\) on the graph. As \(x\) ranges
over \(\Z\), the pairs \((x,Z)\) are Zariski dense in the
plane, so the graph points are dense on the surface. A
smooth point modulo a rational prime remains smooth after
residue field extension, proving the assertion at finite
places. The rational points also give the infinite places.
\end{proof}

\begin{corollary}\label{cor:dense133}
On each of these rings solvability, finiteness and Zariski
density of the solution set are undecidable even for the
smooth rational surfaces in Theorem~\ref{th:surface133}.
There are families in which the exact count on each input
is prescribed by the number of distinct outputs of a given
program on that input.
\end{corollary}
\begin{proof}
For the count take \(\mathcal B\) with \(x=0\) and with
\(j\) running over the distinct outputs. For the three
decision problems choose a computably enumerable undecidable
set of inputs. At an affirmative input enumerate all
\((x,j)\in\Z\times\mathbb N\), and otherwise enumerate
nothing. Each affirmative fibre over a fixed \(x\) has
infinitely many distinct \(Z\) since \(V\) is unique
given \(x,Z\). These points are Zariski dense by the graph
argument, and the negative inputs have no points over the
ring despite (iii).
\end{proof}

\section[Four coordinates on the full real tower]{Four coordinates over the full localised ring of the infinite real tower}
\label{sec:real133}

On the real tower \(K_\infty\) we can dispense with the
restriction at two in Theorem~\ref{th:tower133}(ii).
We use a pair of circles to recover rationality and count
the first coordinates of solutions. The sparse-support
projection of~\cite[Corollary labelled \texttt{cor:five70}]{Real70new}
used five coordinates. The construction of~\cite{Circle71new}
uses three auxiliary coordinates for a rationality test.
We adapt it to a variable denominator and an infinite support.
This gives a four-coordinate projection with two prescribed
denominator primes. The statement concerns arbitrarily sparse
supports. The elliptic constructions over other supports
in~\cite{Elliptic72new} also give results in three coordinates.

\begin{theorem}\label{th:real133}
There is a fixed polynomial \(\Psi(t,Z,A_1,X,R)\) over \(\Z\)
with the following properties. Take \(S\), the relation
\(\mathcal A\) and the designated triples of
Theorem~\ref{th:tower133}. Let \(k\) be a totally real
Galois extension of \(\Q\) that is a directed union of finite
Galois extensions of odd degree in each of which every
\(q\in S\) is inert. This includes every \(K_m\) and
\(K_\infty\). Let \(C\) be any unital subring of
\((\mathcal O_k)_S\) and let \(U=\{q\in S:1/q\in C\}\).
Then
\[
 \begin{split}
   &\{(t,Z)\in C^2:(\exists A_1,X,R\in C)\
                  \Psi(t,Z,A_1,X,R)=0\}\\
   &\qquad=\{(t,Z_{t,j}):(t,j)\in\mathcal A,\
                                   B_{t,j}\subseteq U\}.
 \end{split}
\]
Every solution has all its coordinates in \(\Q\). Each
displayed pair has infinitely many lifts using only the two
primes in \(B_{t,j}\), and both primes are necessary in every
lift. Here a prime is used if it divides a reduced denominator
of at least one coordinate.

For every integer \(t\) the hypersurface in four unknowns is
a geometrically integral rational threefold. All solutions
over the indicated rings are smooth points over \(\Q\).
For any finite set of rational primes there is a Zariski
dense set of smooth rational points integral at all those
primes simultaneously.
\end{theorem}

The polynomial will be independent of the sparsity bound, the
field and the selected prime pairs. For the universal relation
of Corollary~\ref{cor:program133}, ordinary integer tuples
can be coded by the same input polynomials there. In particular
solvability in four variables is undecidable on every ring
\[
                 \Z_S\subseteq C\subseteq(\mathcal O_k)_S .
\]
The projection gives exact counts of distinct outputs. The
full solution set over an affirmative input is infinite.

\subsection{The two circles}

Put \(\theta=\sqrt{-2}\). The following two elementary facts
are variants of the circle argument of~\cite{Circle71new}.
We include the proofs to specify the role of the inverted primes.

\begin{lemma}\label{lem:circle133}
Under the hypotheses on \(k,S\) in Theorem~\ref{th:real133},
let \(s,y\in(\mathcal O_k)_S\) satisfy \(s^2+2y^2=1\) and
\(y\in7(\mathcal O_k)_S\). Then \(s,y\in\Z_S\).
\end{lemma}
\begin{proof}
Work in a finite Galois level \(H\) containing \(s,y\).
For \(\sigma\in\operatorname{Gal}(H/\Q)\) extend
\(\sigma\) by fixing \(\theta\), and put
\(\gamma=s+\theta y\). The quotient \(\sigma\gamma/\gamma\)
is an ordinary unit of \(H(\theta)\). Away from \(S\)
use \(\gamma^{-1}=s-\theta y\). Each \(q\in S\) is three
modulo eight, so \(-2\) is a square in \(\Q_q\).
There is a unique place of \(H\) over \(q\), and its two
extensions are distinguished by the two rational local
roots of \(-2\). Both places are therefore fixed by
\(\sigma\). This proves the unit assertion also at \(S\).

All archimedean absolute values of the quotient are one,
since \(H\) is totally real. The relation
\(\gamma^2\equiv1\bmod7\) holds in the localised ring, and
likewise for \(\sigma\gamma\). Thus
\(((\sigma\gamma/\gamma)^2-1)/7\) is an algebraic integer
of modulus at most \(2/7\) at every embedding. Its norm
forces it to vanish. Since \(\sigma\) has odd order and
fixes \(\theta\), the possibility \(\sigma\gamma=-\gamma\)
is excluded. Comparing coefficients gives the assertion.
\end{proof}

\begin{lemma}\label{lem:odd133}
Fix any prime \(q_0\equiv3\bmod8\) and put
\(C_0=\Z[1/q_0]\). There is an element \(\lambda_0\)
of infinite order and norm one in \(C_0[\theta]\).
Write \(\lambda_0^n=s_n+\theta Y_n\). Given a nonzero
integer \(B_0\), infinitely many distinct nonzero \(Y=Y_n\)
belong to \(2B_0 C_0\). For each such \(Y\), each \(h\ge1\),
and each odd residue class modulo \(Y^hC_0\), infinitely
many distinct values \(Y_{nj}/Y\) for positive odd \(j\)
belong to that class.
\end{lemma}
\begin{proof}
The ring \(\Z[\theta]\) is norm Euclidean, since rounding
the two rational coordinates has squared norm error at most
\(1/4+2/4<1\). As \(-2\) is a square modulo \(q_0\),
the prime splits into distinct conjugate factors.
The ratio of a generator of one factor to its conjugate
has norm one and infinite order by its nonzero valuation.
Use it for \(\lambda_0\). Every positive multiple of a
suitable exponent gives one modulo \(2B_0\) by finiteness
of the quotient. No positive power has zero ordinate, and
a given ordinate determines at most two points.

Put \(Q_j=Y_{nj}/Y\in C_0\), using the binomial expansion.
For each prime \(r\ne q_0\) dividing \(Y\), \(s_n\) is a unit
there and \(v_r(Q_u)=v_r(u)\) for every positive integer \(u\).
The initial term is \(u s_n^{u-1}\). The terms indexed by
\(2i+1\), \(i\ge1\), have order at least
\(v_r(u)-v_r(2i+1)+2i>v_r(u)\).
In the identity
\[
                     Q_{j+2u}-Q_j=2s_{n(j+u)}Q_u
\]
the middle abscissa is also a unit at \(r\), since its
ordinate is divisible by \(Y\). Thus the order of a
difference of values for two odd indices equals that of
the difference of the indices. Taking the positive generator
of \(Y^h C_0\) with the \(q_0\)-part removed, reduction
permutes its odd classes. Each class of indices contains
infinitely many positive integers, giving infinitely many
distinct values by the preceding finite-fibre observation.
\end{proof}

\subsection{A variable divisor}

Use the two polynomials
\[
     d=M(t) Z(Z+g(t)),\qquad w=U_0(t,Z)
\]
from \(P_\circ=dV-w\). Write \(A\) for the fixed integer
in \eqref{eq:mods131}, so that \(w=A^2\) at \(Z=0,-g(t)\).
Define the following integer polynomials.
\begin{align*}
 B&=7(1+t^2)(1+Z^2),& Y&=B A_1,\\
 b&=1+2tY^2+2ZY^4-2XY^6,&
 c_1&=1+d^2,\qquad c_2=1+(dc_1)^2,\\
 U_1&=1-2Y^2,& U_2&=4(1-2Y^2 b^2),\\
 S_0&=d^2Y,& T_0&=\prod_{i=1}^2\big(d+c_i(dX+w)\big).
\end{align*}
With \(N_0=S_0R-T_0\) put
\begin{equation}\label{eq:real133}
 \Psi=N_0^4-2(U_1+U_2)S_0^2N_0^2+(U_1-U_2)^2S_0^4 .
\end{equation}

\begin{proof}[Arithmetic implications in Theorem~\ref{th:real133}]
Take a solution at a finite level \(H\) as in the proof
of Lemma~\ref{lem:circle133} and work in
\(C_1=(\mathcal O_H)_S\). If \(d=0\) then \(Z=0,-g(t)\),
since \(G(t)>0\) at all real embeddings. This gives
\(S_0=0\) and \(T_0=w^2\ne0\), impossible.

For any nonzero \(a\in C_1\), \(1+a^2\) is a nonunit of
\(C_1\). In fact for \(a\in C_1\setminus\{0\}\) let
\[
   \mu(a)=\frac1{[H:\Q]}\sum_{\mathfrak p\nmid S}
               \operatorname{ord}_{\mathfrak p}(a)
                           \log N\mathfrak p .
\]
This is nonnegative and additive on products. It is also
the sum of the normalised logarithms at infinity and over
\(S\) by the product formula. At each real embedding
\(1+a^2>\max(1,|a|)^2\). At every prime above \(S\) we
have \(|1+a^2|_v=\max(1,|a|_v)^2\), since the residue field
has odd degree over a prime three modulo four. Thus
\(\mu(1+a^2)>2h(a)\) for \(a\ne0\), and the weak inequality
holds for \(a=0\). Both \(c_i\) are consequently nonunits.
They are coprime to \(d\) and to each other. If \(Y=0\),
then \(T_0=0\), forcing \(dX+w=-d/c_i\) for some \(i\),
impossible at a noninverted divisor of \(c_i\).

Now \(u=N_0/S_0\) is integral over \(C_1\) by the monic
quartic obtained on division by \(S_0^4\), so \(u\in C_1\).
Hence
\[
          R-u=\frac{(1+c_1(X+w/d))(1+c_2(X+w/d))}{Y}
                     \in C_1 .
\]
At a pole of \(w/d\) outside \(S\), both \(c_i\) are units,
so both factors have a pole. Division by \(Y\) cannot
cancel it. Therefore \(w/d\in C_1\).

Since \(U_1-U_2\equiv-3\bmod7\), the element \(u\) is
nonzero. The quartic gives the identities
\[
       \left(\frac{u+(U_1-U_2)/u}{2}\right)^2=U_1,\qquad
       \left(\frac{u-(U_1-U_2)/u}{2}\right)^2=U_2 .
\]
The first square root and half of the second have squares
in \(C_1\) and hence are in \(C_1\). Apply
Lemma~\ref{lem:circle133} to \(Y,Yb\). The two ordinates
and both abscissas are rational. Thus \(u,Y,b\) are rational.

For each \(\sigma\in\operatorname{Gal}(H/\Q)\) the equation
for \(b\) now gives
\[
             (t-\sigma t)+(Z-\sigma Z)Y^2
                            =(X-\sigma X)Y^4 .
\]
If \(t-\sigma t\ne0\), then
\[
  2\mu(B)\le 2\mu(Y)\le\mu(t-\sigma t)
        \le h(t-\sigma t)\le2h(t)+\log2 ,
\]
contradicting \(\mu(B)\ge\log7+2h(t)+2h(Z)\).
After cancelling this difference and \(Y^2\), the same
argument proves \(Z=\sigma Z\). It also follows that
\(X=\sigma X\). Now \(A_1=Y/B\) and \(R=u+T_0/S_0\)
are rational as well.

Every unital subring \(C\) in the statement satisfies
\(C\cap\Q=\Z_U\), since a reduced rational fraction
generates the inverse of its denominator over \(\Z\).
All visible entries thus belong to \(\Z_U\).
Applying the argument excluding poles to this smaller
rational ring gives \(w/d\in\Z_U\) as well.
Consequently \(P_\circ(t,Z,w/d)=0\) over \(\Z_U\).
Theorem~\ref{th:tower133}(ii) gives exactly the asserted
restriction on \((t,Z)\). In particular \(t\in\Z\).
Applying the same argument to the ring generated by the
entries of this solution shows that both primes of the
designated pair must occur among their denominators.
\end{proof}
\subsection{Lifting with two primes and the geometry}

\begin{lemma}\label{lem:lift133}
Fix ordinary integers \(t,Z\) with \(d\ne0\), and put
\(V=w/d\). Let \(q_0\equiv3\bmod8\) be any prime.
For each of infinitely many rational values of \(A_1\)
there are infinitely many rational values of \(X\) giving
a rational solution of \eqref{eq:real133}. One may take
\(A_1,X\in C_0=\Z[1/q_0]\) and \(R\in C_0[V]\).
\end{lemma}

\begin{proof}
Take \(Y=Y_n\) from Lemma~\ref{lem:odd133} with \(B_0=B\)
and set \(A_1=Y/B\). The nonzero ordinates may be chosen
in infinitely many ways. For each prime \(r\ne q_0\) of
positive order on \(Y\) at which \(V\) is integral,
choose \(X_*\) modulo \(r^{v_r(Y)}\) so that
\[
                   (1+c_1(X_*+V))(1+c_2(X_*+V))
                         \equiv0\bmod r^{v_r(Y)} .
\]
This is possible because \(c_1,c_2\) are coprime. Use one
integer \(X_*\) by the Chinese remainder theorem.
Choose positive odd \(j\) with
\[
       Q_j\equiv1+2tY^2+2ZY^4-2X_*Y^6\bmod Y^8 C_0 .
\]
The right hand side is odd, so infinitely many different
values \(Q_j\) work. Set
\[
       X=\frac{1+2tY^2+2ZY^4-Q_j}{2Y^6}.
\]
Then \(X-X_*\in (Y^2/2)C_0\subseteq Y C_0\), as \(2\mid Y\).
Thus \(X\in C_0\), \(b=Q_j\), and both circles are realised
by the chosen powers. With \(u=s_n+2s_{nj}\) the quartic
identity holds. Taking
\[
                R=u+\frac{(1+c_1(X+V))(1+c_2(X+V))}{Y}
\]
gives an element integral at every prime other than \(q_0\)
and the denominator primes of \(V\), exactly as required.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:real133}]
Apply Lemma~\ref{lem:lift133} at the designated \(t,Z_{t,j}\)
with \(q_0\) either prime of \(B_{t,j}\). The ring \(C_0[V]\)
then inverts precisely that pair, giving the reverse implication
and infinitely many lifts in every required ring.

Fix an ordinary integer \(t\). Over
\(\overline{\Q}(Z,A_1,X)\), \(U_1,U_2\) have independent
square classes. Indeed \(U_1\) has two simple roots as
a polynomial in \(A_1\) over \(\overline{\Q}(Z)\).
Over \(\overline{\Q}(Z,A_1)\) the element \(U_2\) has
two simple zeros in \(X\), where \(U_1\) is constant.
Thus \(\sqrt{U_1}+\sqrt{U_2}\) has degree four by its
four distinct conjugates. The equation is irreducible
in \(R\) over the fraction field. Its leading coefficient
is \(S_0^4\) and its constant term is \(T_0^4\) modulo
\(S_0\). A divisor of \(d\) cannot divide \(T_0\), since
\(T_0=w^2\) at \(d=0\). Modulo a prime factor of \(Y\)
not dividing \(d\), each factor of \(T_0\) is nonzero
as a polynomial in \(X\), since it is either linear or
equal to the nonzero residue of \(d\). Hence the equation
is primitive. This proves geometric integrality.
The square root identities identify its function field
with that of two independent copies of \(s^2+2y^2=1\)
and one free coordinate \(Z\). Indeed the ordinates are
\(Y,Yb\), which together with \(Z\) recover \(A_1,X\)
on the open set \(BY\ne0\). Each conic has the rational
point \((1,0)\), proving rationality.

At every solution in the indicated rings the quantities
\(S_0,u,U_1,U_2\) are nonzero, the last two by reduction
modulo seven. Also \((u^2-U_1-U_2)^2=4U_1 U_2\).
The derivative in \(R\) is
\(4S_0^4 u(u^2-U_1-U_2)\ne0\), so these points are smooth.

Finally let a finite set of rational primes be given.
At fixed \(t\) the local construction in the proof of
Theorem~\ref{th:surface133}, applied directly to
\(P_\circ(t,Z,V)=0\), gives infinitely many ordinary
integers \(Z\) with \(d\ne0\) and \(V=w/d\) integral at
all the given primes. In Lemma~\ref{lem:lift133} choose
\(q_0\equiv3\bmod8\) outside this finite set and different
from seven. Its rational lifts have \(Y,Yb\) integral and
divisible by seven at that place, because
\(Y\in 2B C_0\) and \(b\in C_0\). Hence their two circles
also have nonzero abscissas, and \(U_1-U_2\ne0\), proving
smoothness by the same derivative. The projections to
\((Z,A_1,X)\) are Zariski dense in three-space by successive
infinitude. Their closure on the irreducible threefold must
therefore have dimension three, as required.
\end{proof}

\begin{corollary}\label{cor:real133}
On the universal support one polynomial, with polynomial
input substitutions, represents every computably enumerable
relation on ordinary integer tuples by a single equation
in four unrestricted unknowns simultaneously on all rings
\(\Z_S\subseteq C\subseteq(\mathcal O_k)_S\) in
Theorem~\ref{th:real133}. It rejects tuples having a
noninteger entry. Each affirmative input has solutions
whose denominators together use exactly two primes.
For a computably enumerable complete set this projection
cannot be replaced by the same equation over \(\Z\).
\end{corollary}
\begin{proof}
Use \(t=2^b(2W_r(\mathbf e)+1)\) as in
Corollary~\ref{cor:program133}, with any padding index.
The descent proof there for \(W_r\) uses only total reality,
odd degree, normality and the residue field condition at
\(S\), all valid here. The theorem applies to the entire
tuple since it first forces \(t\in\Z\). If \(C=\Z\) then
\(U=\varnothing\), and the prescribed projection is empty
for all inputs.
\end{proof}

\section[One support in every odd degree]{One support in every odd degree}
\label{sec:odd133}

\begin{corollary}\label{cor:odd133}
One may choose the data of Theorem~\ref{th:real133} with
the following additional property. For every odd positive
integer \(n\) there is an effectively specified totally real
cyclic extension \(H_n/\Q\) of degree \(n\) in which all the
primes of the same \(S\) are inert. The four-coordinate
conclusion therefore holds simultaneously on their full
localised integer rings. It also holds on each of the
following infinite composita.

Fix in advance a finite set \(E\) of odd primes containing
three. The choice \(E=\{3\}\) keeps all constants of
Section~\ref{sec:tower133} unchanged. For each \(\ell\in E\) include
the cyclotomic \(\Z_\ell\)-extension of \(\Q\). For each
odd \(\ell\notin E\) one may further include a selected
cyclic field of any prescribed degree \(\ell^a\), with at
most one such choice for each \(\ell\). All choices of the
exponents use the same support and equation. For a given
\(E\) the fixed constants may be chosen before any of these
choices are made.
\end{corollary}

\begin{proof}
If \(E\ne\{3\}\), multiply \(Q_0\) in
Section~\ref{sec:tower133} by
\(\prod_{\ell\in E,\ \ell\ne3}\ell^2\) before choosing
\(\Delta=Q_0\lambda\). After this choice take the prime
\(p\equiv2\bmod9\) above \(2^{6000}(27A\Delta)^{1200}\)
and all members of \(E\), then form the enlarged \(\beta\)
as in Theorem~\ref{th:reject131}. In either version \(p\)
is prime to \(2A\Delta\) and to all additional factors of
the enlargement, and the polynomial identities for \(E(t)\)
in Section~\ref{sec:geom131} are unchanged in form. Here
the set \(E\) of primes is distinct from the polynomial
denoted by \(E(t)\). At the primes \(\ell\ne3\) of \(E\)
impose the prescription
\(c\equiv1+\ell\bmod\ell^2\). This is a unit class and is
compatible with \(c\equiv0\bmod M\), since
\(G(t)\equiv1\bmod\ell\) at integral requests. As \(Q_0\mid f\),
all the prime forms have this same residue.
Thus \(v_\ell(q^{\ell-1}-1)=1\) for each \(q\in S\).
For \(\ell=3\) the original prescription gives the same
valuation. Successive powering shows that \(q\) generates
the cyclic Galois group of each degree \(\ell^j\) subfield
of \(\Q(\zeta_{\ell^{j+1}})\). These are the finite levels
used for \(\ell\in E\).

Enumerate the pairs \((\ell,a)\) with \(\ell\) an odd prime
outside \(E\) and \(a\ge1\), one per round, including rounds
without requests. For the current pair choose a new prime
\(w\) exceeding \(p\), all earlier choices, all previous
support primes and \((200\ell^{54})^2\), with
\[
   w\equiv1\bmod\ell^a,\qquad w\equiv3\bmod4,\qquad
   q\text{ not an }\ell\text{-th power modulo }w
                         \quad(q\in T_{\rm old}) .
\]
Here \(T_{\rm old}\) is the finite support already selected.
We explain existence even when \(\ell\) itself occurs in
that support.

Put \(F=\Q(\zeta_{\ell^a},\mathrm i)\) and write
\(q_1,\ldots,q_s\) for the old primes. Over \(F\), adjoining
their positive real \(\ell\)-th roots gives Galois group
\((\Z/\ell\Z)^s\). Indeed the group embeds into this vector
space by its multipliers on the roots. A proper subgroup
would have a nonzero annihilator, so for some
\(0\le b_i<\ell\), not all zero, the positive real root
of \(X^\ell-\prod q_i^{b_i}\) would lie in \(F\).
The field generated by that root has degree \(\ell\),
since the denominator of its valuation at a prime with
\(b_i\ne0\) forces ramification index divisible by \(\ell\).
This real field is not normal, whereas every subfield of
the abelian field \(F\) is normal over \(\Q\).

There is an automorphism of the resulting splitting field
fixing \(\zeta_{\ell^a}\), sending \(\mathrm i\) to
\(-\mathrm i\), and multiplying each chosen root by
\(\zeta_\ell\). Indeed extend the prescribed automorphism
of \(F\) and adjust its multipliers by the group just
computed. All conjugates have the same action on \(F\)
and nontrivial multipliers on every root, since conjugation
only rescales the exponents by units modulo \(\ell\).
Chebotarev's theorem~\cite[Theorem 8.31]{Cheb51} supplies
arbitrarily large primes in this conjugacy class.
Reduction of the Frobenius formula gives
\(q_i^{(w-1)/\ell}\ne1\bmod w\) for each \(i\).
The search uses just the displayed finite residue tests.
The cyclic degree \(\ell^a\) subfield of \(\Q(\zeta_w)\)
is totally real since \(\ell\) is odd, and the nonpower
conditions give inertness of every old support prime.

To preserve this property for future requests, at every
already chosen \(w\), including the one just chosen, require
each of the \(54\) forms to be nonzero and outside
\((\mathbf F_w^\times)^\ell\).
The common slope is a unit at \(w\), because
\(w\equiv3\bmod4,\ w>p\) and \(G(t)\) is a sum of one
and a square at an integer request. For the same reason
\(w\nmid F(t)\). Since every \(2^j-2^i\) with \(i<j\)
divides \(A\), the shifts \(s_i=2^i f(t)\) are pairwise
distinct modulo \(w\). In particular the fixed difference
\(h\) of Lemma~\ref{lem:pair133} is a unit at \(w\).
It is unchanged when the running variable is restricted to
a further arithmetic progression.

For \(\ell\ge59\) a union bound excludes at most
\(54(1+(w-1)/\ell)<w\) classes. To handle all the smaller
primes as well, choose \(a_0\in\mathbf F_w^\times\) that
is not an \(\ell\)-th power. Over the line with coordinate
\(b\) consider the cover
\[
            y_i^\ell=(b+s_i)/a_0,\qquad 0\le i<54 .
\]
Its function field stays a field of degree \(D_1=\ell^{54}\)
over the algebraic closure of the constants. Indeed the
orders at the \(54\) distinct finite zeros give independence
modulo \(\ell\)-th powers, and the same annihilator argument
as above applies over \(\overline{\mathbf F}_w(b)\).
Ramification is tame and restricted to the zeros and
infinity. Thus the smooth projective model has
\(2g-2\le53D_1\) by Riemann--Hurwitz. Removing the points
over these \(55\) places leaves at least
\[
           w+1-(2+53D_1)\sqrt w-55D_1>0
\]
rational points by Hasse--Weil and the choice of \(w\).
Each such point gives the desired residue for
\(b=Q_0Mn+c\), since every \(b+s_i\) is \(a_0\) times
a nonzero \(\ell\)-th power.
These primes are distinct from the primes in
\eqref{eq:rejectv131}, which are one modulo four.
The additional progressions preserve admissibility, as all
values are nonzero at their moduli. At each round there
are only finitely many such congruences with fixed moduli,
so the prime count, the power saving and the effective
list comparison in Lemma~\ref{lem:pair133} are unchanged.

Finally the Galois groups in each finite compositum with
one component per rational prime have coprime orders.
Their direct product is cyclic and the common Frobenius
is a generator. This gives the required \(H_n\) by the
prime factorisation of \(n\), and the directed unions
satisfy the hypotheses of Theorem~\ref{th:real133}.
The assertion does not combine two independently chosen
components of positive powers of the same prime. With
\(E=\{3\}\) the extra conditions only refine each search
for \(S\). Theorems~\ref{th:tower133} and~\ref{th:surface133}
continue to apply to the full complex layers and to the
order in their union. The extra real fields are used
only in Theorem~\ref{th:real133}.
\end{proof}
\subsection{The same prime pairs at the finite real and complex levels}

The preceding four-coordinate statement applies directly
to a union. At any particular finite level we can retain
the two-coordinate counts and the smooth rational surfaces
by including that level in all sufficiently late comparisons.

\begin{theorem}\label{th:cofinite133}
In Corollary~\ref{cor:odd133} one can choose the same support
simultaneously for the following further assertions.
Let \(H\) range over every finite compositum allowed there,
including the trivial field, and put \(H'=H(\zeta_3)\).
For each \(H'\) there is a computable finite exceptional
list and a computable bound \(b_{H'}\) giving
Theorem~\ref{th:tower133}(i) with \(L_m\) replaced by \(H'\).
The finite-level statements of
Corollary~\ref{cor:program133} and
Theorem~\ref{th:surface133} therefore hold over every
\[
                    \Z_S\subseteq R\subseteq(\mathcal O_{H'})_S .
\]
In the assertion about arbitrary tuples in
Corollary~\ref{cor:program133} the upper ring is
\((\mathcal O_H)_S\).
In particular there is an effectively specified field of
each odd degree and each twice-odd degree with these conclusions for the full
localised ring of integers. The polynomial \(P_\circ\)
and the support do not depend on that degree.
\end{theorem}

\begin{proof}
Each \(H\) is totally real, abelian and of odd degree.
For each \(q\in S\) the prime is inert in \(H\), and
\(q\equiv2\bmod3\) gives inertness in \(\Q(\zeta_3)\).
The two degrees are coprime, so \(q\) is inert in \(H'\)
as well. The same statements hold for all previous support
primes when a new field is introduced and for each new
prime candidate meeting the prescribed progressions.
Primes outside the support that satisfy only the original
two congruences need not be inert in \(H\).

For a fixed \(H\), use the list argument of
Lemma~\ref{lem:list133} with \(d=[H:\Q]\). Throughout
that argument and the comparison below restrict possible
denominator primes to those satisfying the two initial
congruences and inert in \(H\). This is a decidable test.
The same primitive presentation \(t=n/a\) exists because
these primes are inert. Their odd residue degrees exclude
square roots of \(-1\), so the estimates for \(F_t,G_t\),
the positive valuation mass of \(1-z\), and the height
of \(J(z)\) are unchanged. Neither these estimates nor
the determinant argument for bounded supports assume
inertness of the auxiliary prime \(p\).

The initial list need only be finite here. For empty support
one omits the reduction of the ordinary unit at \(p\).
If \(H=\Q\) there are just the two units to check.
Otherwise the totally real field \(H\) has positive
unit rank. The archimedean estimate of
Lemma~\ref{lem:list133}, with fundamental units and the
final sign to exponent one, gives
\[
       h(z)-\log2\le h(z)/10+C_H\log(2+h(z))
\]
with effective constant. This suffices for the same finite
enumeration. Thus no condition on \(p\) in the extra fields
is necessary.

The comparison at \(H\) uses the list \((F_{t'})=(F_t)\)
as in Lemma~\ref{lem:pair133}. For the sieve of cube values,
replace \(r\equiv1\bmod3^{m+1}\) by
\(r\equiv1\bmod f_H\) with \(f_H\) any common multiple
of three and of the cyclotomic conductors used to construct
\(H\). These primes split completely in \(H\), and the
prime number theorem in progressions gives the same
estimate with a constant depending on \(H\).
The remaining valuation tests, the norm estimate for
\(\eta\), and the conclusion \(t'=t\) use only total reality,
odd degree and inertness at the support.

For clarity the descent to \(H\) from the CM field \(H'\)
also covers a ramified \(\lambda\). At every prime
\(\mathfrak l\) over \(\lambda\) we have
\[
 z-1=g(t)/Z\in\lambda\mathcal O_{H',\mathfrak l},
 \qquad F(t)-2\in\lambda\mathcal O_{H',\mathfrak l},
\]
since \(Z\) is a unit there, \(\lambda\mid\Delta\) and
\(\lambda\mid\beta\). These are congruences modulo the
rational integer, including its ramification multiplicity.
Exactly as in Lemma~\ref{lem:cm133}, \(z/\bar z\) is an
ordinary unit. Its difference from one lies in
\(\lambda\mathcal O_{H'}\) and has modulus at most two
at all embeddings. The norm gives \(z=\bar z\).
The argument for \(F(t)/\overline{F(t)}\) now applies
unchanged, with the same ideal congruence since two is
a unit at \(\lambda\). Consequently \(t,Z,V\) all lie in
\(H\). This works before any comparison and at every
finite stage in which the support is inert in \(H'\).

In round \(m\) retain \(K_m\) and include all finite
composita from the first \(m\) conductor choices and the
first \(m\) levels at primes in \(E\), with at most one
component for each prime. Include all subchoices as well,
so the finite collections increase. Choose the new conductor
before the prime search of this round, even if there is
no request. Each specified field is then present from an
effective finite stage onwards.

During a search take the union of the finite sets of
rational primes \(\mathcal P\) in Lemma~\ref{lem:pair133}
over the active fields. There is no conflict at a prime
occurring in several sets. The exponent prescribed by
\eqref{eq:rejectv131} depends on the single rational integer
\(G_t\) of the request. When \(r\nmid G_t\) the forbidden
classes are determined by the same rational forms \(L_i\)
and the same \(J\) in every field. Their number is still
at most \(54+54\binom{54}{2}\), independent of the number
of fields. All these primes are one modulo four, hence
distinct from the new conductors \(w\). The prescribed
congruences therefore give one common progression. Every
new pair supplies the same rational designated triple in
all active fields. The exceptional estimates have the same
power saving for each field, and at this stage there are
only finitely many fields. Their union is negligible as
the search scale tends to infinity with the stage fixed.
The simultaneous comparison of the complete finite lists
terminates. The proof uses no uniform estimates as the
level tends to infinity.

At the first active stage for \(H\), remove the designated
points from its finite list to form the exceptions. Later
rounds add only their designated points to this list.
The input substitution excludes the exceptions as before.
More generally, with discrete normalisation at a place
\(\mathfrak p\mid2\), the substituted input has order
\(b\,\operatorname{ord}_{\mathfrak p}(2)\), so one may
take \(b_{H'}\) larger than all orders of nonzero
exceptional inputs there. All coding and local arguments
in Theorem~\ref{th:surface133} persist since \(H'\) is
Galois and five is not inverted. The real tuple argument
uses just the properties of \(H\) already verified.
For degree \(n\) odd take \(H_n\), and for degree \(2n\)
with \(n\) odd take \(H_n(\zeta_3)\).
\end{proof}

\section[Real towers of even degree]{The full real tower at any finite set of primes}
\label{sec:even133}

At primes inverted in a layer of even degree the residue
field can contain a square root of \(-1\). This affects
both the two forms used to compare possible inputs and
the proof that an auxiliary factor is a nonunit.
We replace both uses of \(1+x^2\) by cyclotomic polynomials
of a suitable prime order.

Let \(E_0\) be a finite set of primes containing two and
three. There is no loss in adjoining these primes to a
smaller prescribed set. Let \(K(E_0)\) be the compositum
of the real cyclotomic \(\Z_\ell\)-extensions of \(\Q\)
for \(\ell\in E_0\). For an integer \(n\ge1\) supported
on \(E_0\) write \(H_n\) for the compositum of the layers
of degrees \(\ell^{v_\ell(n)}\). In particular its part
of degree \(2^a\) is \(\Q(\zeta_{2^{a+2}})^+\).
The layers form a directed family of totally real cyclic
fields and \([H_n:\Q]=n\).

\begin{theorem}\label{th:even133}
Given \(E_0\), there are fixed integer polynomials
\(P_E(t,Z,V)\) and \(\Psi_E(t,Z,A_1,X,R)\), with
\(P_E\) linear in \(V\) and of degree \(54\) in \(Z,V\).
For each relation and sparsity bound in
Theorem~\ref{th:geom131} one can choose a single recursive
support \(S\) and designated triples with the two sparsity
bounds and the disjoint pairs \(B_{t,j}\) of that theorem.
Each \(q\in S\) is inert in every \(H_n\).
\begin{enumerate}
\item At every finite layer \(H_n\), and over a specified
CM quadratic extension \(H_n'\) of that layer, the complete
description in Theorem~\ref{th:tower133}(i) holds for
\(P_E\), with a computable finite exceptional list.
For the universal relation one thus obtains two-variable
undecidability and the exact three-variable counts on
smooth rational surfaces of Theorem~\ref{th:surface133},
including its local conclusions. The exponent of two
used to remove exceptions may depend on \(n\).
\item Over every unital subring of
\((\mathcal O_{K(E_0)})_S\), \(\Psi_E\) has exactly
the projection in Theorem~\ref{th:real133}, with
\(U=\{q\in S:1/q\in C\}\) for the chosen subring \(C\).
All its solutions are rational. Each projected pair has
infinitely many lifts supported on its own two primes,
and both are necessary. The geometric and approximation
conclusions of that theorem hold. In particular the
universal construction gives undecidability with four
unknowns simultaneously on all
\[
                  \Z_S\subseteq C\subseteq
                             (\mathcal O_{K(E_0)})_S.
\]
\end{enumerate}
The polynomial input substitutions can be taken to reject
all tuples with a noninteger entry over the indicated
real rings.
\end{theorem}

For example \(E_0=\{2,3\}\) includes the full compositum
of the real towers at two and three. The prime order in
the proof can then be \(11\), with residue \(2\bmod11\)
of order ten. Since \(5\nmid 2^a3^b\), neither primitive
eleventh roots nor their negatives occur as zeros of
the corresponding forms in the residue fields. For any
finite list of positive degrees the theorem supplies one
support and one pair of polynomials for a cyclic totally
real field of each degree on the list. The construction
chooses these fields. It need not work for a field given
in advance.

\subsection{An inert support and two reciprocal forms}

Choose an odd prime \(r_0\notin E_0\), then a prime
\(l>53\) outside \(E_0\) with \(r_0\mid l-1\), by
Dirichlet's theorem. The argument also allows \(l=11\)
in the example, by replacing the residue prescribed at
eleven. Put \(s=l-1\) and
\[
             D_l(x)=1+x+\cdots+x^s .
\]
Use \(Q_0\) divisible by eight, nine, all primes at most
\(53\), the squares of all odd primes of \(E_0\), and
\(l\), taking their least common multiple.
Prescribe a unit residue modulo \(Q_0\) by requiring
\[
 \begin{aligned}
 q&\equiv3\pmod 8,\qquad q\equiv2\pmod 9,\\
 q&\equiv1+\ell\pmod{\ell^2}
                   &&(\ell\in E_0\setminus\{2,3\}),\\
 q&\equiv g_l\pmod l ,
 \end{aligned}
\]
where \(g_l\) is any primitive root modulo \(l\).
Use residue one at the remaining primes.
The odd parts of the order calculation are those of
Corollary~\ref{cor:odd133}. At two the group modulo
\(2^{a+2}\) is generated by \(-1\) and \(5\), the latter
of order \(2^a\) for \(a\ge1\), by successive squaring.
For \(q\equiv3\bmod8\) we have \(q=-5^j\) in the group
with \(j\) odd. Thus the Frobenius generates the real
quotient. The degrees at different primes are coprime,
which proves inertness in \(H_n\).

We can arrange inertness in \(H_n'\) as well. If \(n\)
is odd take \(H_n'=H_n(\zeta_3)\). For \(n=2^a n_0\)
with \(a\ge1\) and \(n_0\) odd, take the character modulo
\(2^{a+3}\) with
\[
         \chi(5)=\zeta_{2^{a+1}},\qquad \chi(-1)=-1 .
\]
Its kernel fixes a cyclic field of degree \(2^{a+1}\).
The square of the character cuts out the real field of
degree \(2^a\), since its kernel is generated by \(-1\)
and \(5^{2^a}\). Complex conjugation is nontrivial.
The value \(\chi(q)=\zeta_{2^{a+1}}^{j+2^a}\) is primitive.
Compose the field with \(H_{n_0}\) to get \(H_n'\).
Its maximal real subfield is \(H_n\). These CM extensions
are used separately and are not required to be nested.

In \eqref{eq:mods131} keep \(A,J,\lambda\), choosing
\(\lambda\) also prime to \(Q_0\). Take \(\Delta=Q_0\lambda\)
and \(p\) larger than all prescribed primes and than
\(2^{6000}(A\Delta l^3)^{1200}\). Use the enlarged
\(\beta\) of Theorem~\ref{th:reject131}, in particular
\(\beta>l^2+1\). Take the permitted primes to be those
above \(p\) in the specified class. Make the substitutions
\[
                  F(t)=D_l(\beta t),\qquad
                  G(t)=D_l(-\beta t).
\]
Use the same definitions of \(f,g,M,H(Z),H_0,E(t),U_0\)
and of the final linear equation to define \(P_E\).
In fact
\[
       (x-1)D_l(x)=x^l-1,\qquad (x+1)D_l(-x)=x^l+1 .
\]
Thus the ideal of \(F,G\) contains two, and two is a unit
modulo \(G\) since \(\beta\) is even. Both polynomials are
one modulo every prime of \(\beta\). This proves the needed
comaximality and supplies \(E(t)\) as before.
No permitted prime divides either value at any integral
argument in \(H_n\). The residue field has size \(q^n\),
and \(l\nmid q^n-1\) since \(r_0\nmid n\). In particular
neither sign of an element of this field can have order
\(l\).

Here are two real estimates that will replace the old
quadratic comparisons. For real \(x\) we have
\begin{equation}\label{eq:ratioeven133}
 D_l(x)\ge\tfrac12\max(1,|x|^s),\qquad
       1/l\le L(x):=D_l(x)/D_l(-x)\le l .
\end{equation}
The first follows for \(x<0\) by division of
\(1+|x|^l\) by \(1+|x|\), and is immediate for \(x\ge0\).
For \(x>1\),
\[
         \frac{d}{dx}\log L(x)
           =\frac{2l x^{l-1}}{x^{2l}-1}-\frac2{x^2-1}<0
\]
by the strict arithmetic-geometric mean inequality on
\(1,x^2,\ldots,x^{2(l-1)}\). Also \(L(1)=l\),
\(L(1/x)=L(x)\) for \(x\ne0\), \(L(-x)=1/L(x)\)
and \(L(x)>1\) for \(x>0\). Thus \(L(x)=L(y)\) for
real arguments implies \(x=y\) or \(xy=1\).

\subsection{Comparison at a finite level}

\begin{proof}[Proof of Theorem~\ref{th:even133}(i)]
We detail the changes in Lemmas~\ref{lem:list133},
\ref{lem:pair133} and~\ref{lem:cm133}. At a finite real
level let \(t'=u/a\) be in primitive form with \(a>0\)
supported on the current finite set \(T\). Put
\[
          F_{t'}=a^s D_l(\beta u/a),\qquad
          G_{t'}=a^s D_l(-\beta u/a).
\]
These algebraic integers are units over every permitted
prime by the residue calculation or, at divisors of \(a\),
by the top term and primitivity. They are coprime by
the identities above. At every embedding each is at least
\(\max(a^s,|\beta u|^s)/2\).
Use \(\ell(\cdot)\) for normalised logarithmic ideal norm
as in Lemma~\ref{lem:list133}. For \(z=(Z+g(t'))/Z\)
we get precisely
\[
 \begin{aligned}
 \log p+2000\ell(G_{t'}) &\le 54h(z)+2916\log 2,\\
 \ell(A\Delta F_{t'}^3)&\le\log(A\Delta l^3)+3\ell(G_{t'})
                                  < h(z)/10-1 .
 \end{aligned}
\]
The last step uses \(2000>10\cdot54\cdot3\) and the lower
bound on \(p\). Thus the mass outside \(T\) is small enough
for both logarithmic estimates of Lemma~\ref{lem:list133}.
For empty \(T\) use the fixed unit group as in
Theorem~\ref{th:cofinite133}. Each conjugate of \(G_{t'}\)
is at least \(1/2\), so its norm bounds every conjugate
and then \(a\) and every conjugate of \(u\). This proves
the same effective finiteness and uniform height estimates.

For a request at ordinary \(t\), bound the list
\((F_{t'})=(F_t)\) in exactly this way using \(F_{t'}\).
For each rational prime below \(G_{t'}\), the only facts
needed to impose \eqref{eq:rejectv131} are that it misses
\(\beta F_t\), exceeds \(54^3\) and preserves the distinct
roots of \(J\). They follow from coprimality and the
enlargement of \(\beta\). No condition modulo four on
these primes is needed here. The forms with common
slope \(Q_0 M(t)\) use a constant congruent to the
prescribed class modulo \(Q_0\) and to zero modulo \(M(t)\).
The prime count and cubic sieve of Lemma~\ref{lem:pair133}
apply, taking the sieve primes split completely by their
class modulo a multiple of three and the conductor.
The constant case uses the new bound for \(a\).
For a permutation, at primes of \(A\) the values of \(F\)
are now units, so the same argument gives equality of
the two \(F\)-ideals and \(G_{t'}\mid G_t\).

Consequently \(G_tF_{t'}/(G_{t'}F_t)\) is an algebraic
integer congruent to one modulo \(\beta\), because both
homogeneous values reduce to \(a^s\) with \(a\) a unit
there. The real estimate \eqref{eq:ratioeven133} puts its
conjugates between \(l^{-2}\) and \(l^2\). The norm of
the difference from one forces equality to one. Thus
\(L(\beta t')=L(\beta t)\) at a real embedding. Either
\(t'=t\), or \(\beta^2tt'=1\), impossible above two.
This replaces the quadratic argument for identifying
the input.

Finally at CM level \(z/\bar z\), and then
\(F(t')/\overline{F(t')}\), are units congruent to one
modulo \(\lambda\) as in Theorem~\ref{th:cofinite133},
using \(F(t')\equiv1\bmod\lambda\). Thus \(F(t')\)
is real. If \(t'\ne\bar t'\), divide
\(F(t')-F(\bar t')=0\) by \(\beta(t'-\bar t')\).
The result is one modulo two, a contradiction.
The descent and list comparison follow.

Use the cofinal sequence \(n_j=(\prod_{\ell\in E_0}\ell)^j\)
of real layers and compare complete lists at stage \(j\)
over \(H_{n_j}\). Later real layers contain each previous
real layer. Descent makes the finite-level exception list
over \(H_n'\) identical with that over \(H_n\).
An exponent of two larger than the orders of the nonzero
exceptional inputs removes the list, including at ramified
places. At \(H_1=\Q\) the empty support list is empty
by the strict height inequality, so the rational projection
is exact without exceptions. The universal enumeration
of Corollary~\ref{cor:program133} at one input and the
construction of Theorem~\ref{th:surface133} now apply.
In the latter proof the integer \(a+1=(5h+1)^2+1\)
is prime to the support already over \(\Q\).
The sign in the descent of \(5X+1\) is forced by its
residue at five. The graph and smooth reduction proofs
use the same \(J\), comaximality and enlargement of
\(\beta\), so hold without change.
\end{proof}

\subsection{Rationality on the full real tower}

\begin{proof}[Proof of Theorem~\ref{th:even133}(ii)]
The circle argument requires one extra observation in
even degree. The proof of Lemma~\ref{lem:circle133}
gives \(\sigma\gamma=\pm\gamma\) for every automorphism
of a real layer. The signs form a character. If nontrivial,
its kernel fixes a quadratic field \(\Q(\sqrt D)\) with
\(D>1\) squarefree, and both coordinates of the circle
are rational multiples of \(\sqrt D\). Every prime of
\(D\) ramifies there and so is outside \(S\). At such
a prime each nonzero rational square of a coordinate
has odd valuation, necessarily positive by integrality.
The equality \(s_1^2+2y^2=1\) for the circle coordinates
is impossible. Hence both coordinates are rational.

In \eqref{eq:real133} now take \(d,w\) from
\(P_E=dV-w\). Retain \(Y=B A_1\) and the formula for
\(b\), replacing the three auxiliary factors by
\[
 B=7D_l(2t)D_l(2Z),\qquad
 c_1=D_l(2d),\qquad c_2=D_l(2dc_1).
\]
They give \(\Psi_E\). For \(a\) integral outside \(S\),
the function \(\mu\) used in Theorem~\ref{th:real133}
satisfies
\[
            \mu(D_l(2a))\ge s\,h(2a)-\log 2 .
\]
At infinity this is \eqref{eq:ratioeven133}. At the
inverted primes the absolute value is exactly
\(\max(1,|2a|_v)^s\) by the residue calculation and
monicity. Also \(h(2a)\ge h(a)\) for these elements, since
two is not inverted and all places over two are integral.
For \(a\ne0\) we have \(h(2a)\ge\mu(2a)\ge\log2\).
Thus \(c_1,c_2\) are nonunits when \(d\ne0\), each one
modulo \(d\), and the second is one modulo the first.
Moreover
\[
                 \mu(B)\ge \log(7/4)+s(h(t)+h(Z)).
\]
In particular \(2\mu(B)\) exceeds both \(2h(t)+\log2\)
and \(2h(Z)+\log2\). The pole exclusion, recovery of the
two circles and conjugate difference argument of
Theorem~\ref{th:real133} now force every coordinate to
be rational. The proof over the rational part of the
subring and the lifting argument of Lemma~\ref{lem:lift133}
use only these coprimalities and \(7\mid B\).
The geometric proof still applies since at fixed integer
\(t\) the new \(B\) is a nonzero polynomial in \(Z\) and
\(T_0=w^2\) at \(d=0\).

For tuple inputs the old quadratic encoding also needs
a change. For \(a=(5X+1)^2,\ c=(5Y+1)^2\) put
\[
         H=1+\sum_{i=0}^s a^i c^{s-i},\qquad W=H^2+a .
\]
For ordinary integers \(0\le a\le H\), so \(W\) recovers
\(H\), then \(a\), then \(c\) by strict increase on the
nonnegative real axis. The signs are determined modulo
five. Over a real layer, if either input has negative
order at an inverted prime, the sum has order
\(s\min(v(a),v(c))\). In case of a tie this follows from
the absence of primitive \(l\)-th roots in the residue
field. Thus \(W\in\Z\) implies integrality of both inputs.
At all real embeddings \(0\le a\le H\), so the conjugates
of \(H\) lie in \((\sqrt W-1/2,\sqrt W]\).
Their differences are algebraic integers of modulus below
one in every embedding. Therefore \(H,a\) are rational,
and strict increase forces \(c\) rational as well.
A conjugation negating \(5X+1\) or \(5Y+1\) is impossible
modulo five. Iterating as in Corollary~\ref{cor:program133}
gives the asserted tuple substitutions. On real layers,
to reject nonintegral external inputs also on the surfaces,
combine the tuple code with \(X\) using this new \(W\)
once more. For fixed ordinary inputs its value is still
a nonconstant polynomial in \(X\), as required for the
graph argument. The asymmetric code in
Theorem~\ref{th:surface133} on CM layers is used only
for ordinary integer external inputs.
\end{proof}

The support depends on the construction and contains
infinitely many primes for the universal relation.
Removing them all leaves no designated pair.
The conclusion therefore does not transfer to
\(\mathcal O_{K(E_0)}\) or to the ordinary integers.

\begin{corollary}\label{cor:allreal133}
There is also a choice of one universal recursive support
\(S\), with the given sparsity bounds, for all positive
degrees at once. For each \(n\ge1\) one can specify a
totally real cyclic field of degree \(n\) and a polynomial
giving the four-coordinate projection of
Theorem~\ref{th:even133}(ii) over every unital subring
of its localised ring of integers. The polynomial may now
depend on \(n\), but the rational designated pairs and the
support do not.
\end{corollary}
\begin{proof}
Take the support in Corollary~\ref{cor:odd133} with
\(E=\{3\}\). Use its degree equal to the odd part of \(n\),
and compose with the real layer at two of degree equal to
the two-part of \(n\). This field is cyclic and the
support is inert by the congruence modulo eight.
Choose any odd prime \(r>3\) not dividing \(n\).
For the conductor \(l=w\) chosen at the step \((r,1)\)
in that corollary, every member of \(S\) is a nonzero
non-\(r\)-th power modulo \(l\). Hence its order there
is divisible by \(r\). The residue field of degree \(n\)
therefore contains no primitive \(l\)-th root.

Retain \(d,w\) in the notation of \eqref{eq:real133}
from the original rational equation \(P_\circ\), with
\(w=U_0(t,Z)\) here denoting the polynomial, independent
of the conductor. Replace only \(B,c_1,c_2\) by the
three factors using \(D_l\) in the preceding proof.
The rationality argument uses just the absence of these
roots, total reality, Galois invariance and inertness.
After rationality is established, the equation \(P_\circ=0\)
is used only over the rational part of the subring.
It has precisely the required projection there by
Theorem~\ref{th:tower133}(ii). The same lifting and
tuple coding give the assertion.
\end{proof}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}